\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{mathtools,amssymb,amsthm}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{caption}
\usepackage{natbib}
\usepackage{microtype}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}

\newcommand{\tw}{\operatorname{tw}}
\newcommand{\bag}{w}
\newcommand{\subhead}[1]{\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\bx}{\overline X}
\newcommand{\by}{\overline Y}
\newcommand{\stage}[2]{\hyperref[#1]{#2}}
\def\poly{\mathrm{poly}}

\definecolor{bccInk}{HTML}{263445}
\definecolor{bccTeal}{HTML}{0B8F83}
\definecolor{bccBlue}{HTML}{285FC6}
\definecolor{bccGray}{HTML}{8C9AAF}
\definecolor{bccRed}{HTML}{BA5558}
\colorlet{ink}{bccInk}
\colorlet{accent}{bccBlue}

\title{Tight Bounds for the Vital and Unique Linkage Theorems}
\author{Jingyang Zhao\thanks{Kyung Hee University. Email: \texttt{jingyangzhao1020@gmail.com}.}
\and
Mingyu Xiao\thanks{University of Electronic Science and Technology of China. Email: \texttt{myxiao@uestc.edu.cn}.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A linkage is vital if it spans its graph and is unique for its prescribed pairs of terminals, called demands. We prove that the maximum treewidth $\ell(k)$ of a graph with a vital linkage of at most $k$ paths satisfies $\ell(k)=2^{\Theta(k^2)}$, determining the optimal bound for the Vital Linkage Theorem up to constant factors in the exponent. We also establish the same tight bound for the Unique Linkage Theorem, requiring only that a linkage exists and every linkage for the same demands spans the graph. Both lower bounds are attained by the same $1$-planar graphs (which admit a drawing in the plane with at most one crossing per edge), with maximum degree three and all terminals of degree one. For the lower bound, we use $O(k)$ demands to force $\Omega(k^2)$ crossings inside small disks. As we open these disks one at a time, the number of disjoint arcs forced across a rectangle at least doubles every two steps. For the upper bound, we find a grid whose rows lie on the linkage. The order of the rows on a surface lets us group the exterior connections into bands and bound their number. Cutting across only $O(k^2)$ bands then gives the desired bound on the number of rows.
\end{abstract}

\section{Introduction}\label{sec:intro}
Let $G=(V,E)$ be a finite simple undirected graph. A \emph{linkage} for pairs $(s_i,t_i)$ with distinct terminals is a set of pairwise vertex-disjoint paths, one for each pair, joining $s_i$ to $t_i$. We call each prescribed pair a \emph{demand}. A linkage $F$ is \emph{vital} if $V(F)=V(G)$ and it is the unique linkage for those pairs. 

The Vital Linkage Theorem of \citet{journal:robertson:JCTB:09} bounds $\tw(G)$ by a function of the number of paths for graphs admitting a vital linkage. The Unique Linkage Theorem, for which \citet{conference:kawarabayashi:STOC:10} gave a shorter proof, bounds $\tw(G)$ by a function of the number of demands under the weaker requirement that a linkage exists for the prescribed demands and every linkage for those demands spans $V(G)$, without requiring uniqueness of the linkage. We study the least such bounds:
\[
   \ell(k)=\max\{\,\tw(G):G\text{ has a vital linkage of at most } k\text{ paths}\,\};
\]
\[
\begin{aligned}
\ell_{\mathrm{u}}(k)=\max\{\,\tw(G):{}&G\text{ admits a linkage for at most } k\text{ demands, and}\\
 &\text{every linkage for those demands spans }V(G)\,\}.
\end{aligned}
\]
Note that using exactly $k$ demands instead of at most $k$ leaves both $\ell(k)$ and $\ell_{\mathrm{u}}(k)$ unchanged: we can add isolated edges as new paths without decreasing the treewidth. Clearly $\ell(k)\le\ell_{\mathrm{u}}(k)$.

\begin{theorem}\label{th:main}
There are absolute constants $c,C>0$ such that for all sufficiently large $k$,
\[
2^{ck^2}\le \ell(k)\le 2^{Ck^2}.
\]
\end{theorem}

\begin{theorem}\label{th:unique}
There is an absolute constant $C'>0$ such that, with the constant $c>0$ from Theorem~\ref{th:main}, for all sufficiently large $k$,
\[
2^{ck^2}\le \ell_{\mathrm{u}}(k)\le 2^{C'k^2}.
\]
\end{theorem}

The lower bounds in both theorems are achieved by the same $1$-planar graphs of maximum degree three with all terminals of degree one.

\paragraph{Previous bounds.}
For planar graphs, \citet{journal:adler:JCTB:17} established an $O(k^{3/2}2^k)$ treewidth threshold for an irrelevant vertex in the Disjoint Paths Problem. In particular, a planar graph with a vital linkage of at most $k$ paths has treewidth $O(k^{3/2}2^k)$. Conversely, \citet{journal:adler:JCTB:19} constructed planar graphs with vital linkages of $k$ paths and treewidth at least $2^k-1$. Thus the planar bound grows as $2^{\Theta(k)}$. For related work on redundant and irrelevant vertices in graphs on surfaces, see \citet{journal:robertson:JCTB:88}, \citet{journal:geelen:JCTB:18} and \citet{conference:golovach:SODA:25}.

For general graphs, \citet[Theorem~1.2]{misc:cavallaro:ARXIV:26} obtained an upper bound of $2^{\poly(k)}$ by a theorem on the distribution of the terminals in grid minors. Theorems~\ref{th:main} and~\ref{th:unique} determine the exponents up to constant factors, with both bounds obtained by studying drawings in a disk.

\subsection{Disk drawings and proof overview}\label{sec:overview}
The \emph{ports} on a disk boundary are terminals paired by demands or ends of edges called \emph{chords}, specified only by their ends. After choosing any subset of chords, we call the terminals and the ends of the chosen chords the \emph{active ports}. A \emph{disk drawing} consists of a choice of chords and a pairing of all active ports by disjoint arcs inside the disk. The arcs and the chosen chords must together form exactly the demanded paths. Thus the arcs give a noncrossing matching of the active ports.
We say simply \emph{drawing} when the disk is clear. When the ports are the ends of horizontal rows, the \emph{straight matching} pairs all ports by joining the two ends of each row, as shown by the blue arcs in Figure~\ref{fig:signed-visits}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.93cm,y=.73cm,>=Stealth, font=\small]
  \foreach \dx in {0,8.2}{
    \begin{scope}[shift={(\dx,0)}]
      \draw[bccGray,rounded corners=3pt] (0,-.38) rectangle (5,2.38);
      \foreach \y in {0,1,2}{
        \draw[bccBlue,line width=1.15pt] (0,\y)--(5,\y);
        \fill[ink] (0,\y) circle(1.7pt);
        \fill[ink] (5,\y) circle(1.7pt);
      }
    \end{scope}
  }
  \draw[->,bccBlue,line width=1.15pt] (2,2)--(2.55,2);
  \draw[->,bccBlue,line width=1.15pt] (3,1)--(2.45,1);
  \draw[->,bccBlue,line width=1.15pt] (2,0)--(2.55,0);
  \draw[bccTeal,thick] (5,2) .. controls (6.2,2) and (6.2,1) .. (5,1);
  \draw[bccTeal,thick] (0,1) .. controls (-1.2,1) and (-1.2,0) .. (0,0);
  \node[left] at (0,2) {$s$};
  \node[right] at (5,0) {$t$};
  \begin{scope}[shift={(8.2,0)}]
    \draw[->,bccBlue,line width=1.15pt] (3,2)--(2.45,2);
    \draw[->,bccBlue,line width=1.15pt] (2,1)--(2.55,1);
    \draw[->,bccBlue,line width=1.15pt] (2,0)--(2.55,0);
    \draw[bccTeal,thick] (0,2) .. controls (-1.55,2) and (-1.55,0) .. (0,0);
    \node[left] at (0,1) {$s_2$};
    \node[right] at (5,1) {$t_2$};
    \node[right] at (5,2) {$s_1$};
    \node[right] at (5,0) {$t_1$};
  \end{scope}
\end{tikzpicture}
\caption{The arrows show how the paths use the rows. Chords are green. On the left, one arc from $s$ to $t$ suffices. On the right, a direct arc from $s_1$ to $t_1$ would isolate $t_2$. The first pair needs the chord, so the second takes the middle row, forcing both outer rows.}
\label{fig:signed-visits}
\end{figure}

We now give an overview of the lower and upper bounds in Theorem~\ref{th:main} (see Figure~\ref{fig:map}).

\paragraph{Lower bound: forcing many rows.}
We use $O(n)$ demands to force $\Omega(n^2)$ crossings inside small disks. Writing $q_t$ for the number of bottom ports after $t$ openings, we track two separators to show that $q_{t+1}\ge q_t+q_{t-1}$. Once all the disks are open, every bottom port must connect to the top, so we can insert a grid along the entire bottom edge.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1pt,y=-.92pt,>=Stealth,font=\small,
head/.style={font=\sffamily\bfseries\small,anchor=west},
stagebox/.style={rectangle,rounded corners=3pt,draw=bccBlue!70,fill=bccBlue!4,minimum height=32pt,text width=188pt,inner sep=4pt,align=center},
other/.style={stagebox,draw=bccTeal!75!black,fill=bccTeal!5},
arr/.style={->,semithick,bccInk}]
\node[head,bccBlue] at (0,0) {Lower bound};
\node[head,bccTeal!80!black] at (224,0) {Upper bound};
\node[stagebox] (a) at (102,30) {\stage{sec:devices}{\textsection\ref*{sec:devices}\quad Arrange $3n^2$ inner disks}\\with $18n-4$ demands};
\node[stagebox] (b) at (102,77) {\stage{sec:slit}{\textsection\ref*{sec:slit}\quad Open an inner disk}\\A minimum slit forces all copies};
\node[stagebox] (c) at (102,124) {\stage{sec:transfer}{\textsection\ref*{sec:transfer}\quad Count the bottom ports}\\$q_{t+1}\ge q_t+q_{t-1}$};
\node[stagebox] (d) at (102,171) {\stage{sec:finishlower}{\textsection\ref*{sec:finishlower}\quad Insert a square grid}\\$\ell(18n)\ge 2^{\Omega(n^2)}$};
\node[other] (e) at (325,30) {\stage{lem:grid}{Grid Lemma (\textsection\ref*{sec:interface})}\\Ordered rows and a surface};
\node[other] (f) at (325,77) {\stage{sec:rigid}{\textsection\ref*{sec:rigid}\quad Force the straight matching}\\using one jump per column};
\node[other] (g) at (325,124) {\stage{sec:bandcount}{\textsection\ref*{sec:bandcount}\quad Count the bands}\\using Euler's formula};
\node[other] (h) at (325,171) {\stage{sec:large}{\textsection\ref*{sec:large}--\textsection\ref*{sec:slack}\quad Draw paths and cut strips}\\$\ell(k)\le 2^{O(k^2)}$};
\foreach \a/\b in {a/b,b/c,c/d,e/f,f/g,g/h} \draw[arr] (\a)--(\b);
\draw[bccGray!65] (213.5,-5)--(213.5,189);
\end{tikzpicture}
\caption{An overview of the proof of Theorem~\ref{th:main}.}
\label{fig:map}
\end{figure}

\paragraph{Upper bound: limiting the number of rows.}
Using the rows and connections supplied by our Grid Lemma (Lemma~\ref{lem:grid}), we can realize every noncrossing matching of active ports, so uniqueness forces the straight matching. We group parallel chords into \emph{bands} (defined in Section~\ref{sec:bandcount}) and use the surface from the Grid Lemma to bound their number. On a surface built from at most $24k^2$ of the largest bands, we resolve all crossings among the demands; cutting back to the disk then bounds the number of rows.

\paragraph{Unique linkages and nonplanarity.}
Section~\ref{sec:spanning} deduces Theorem~\ref{th:unique} from Theorem~\ref{th:main}. 
Finally, Section~\ref{sec:nonplanar} interpolates between the planar bound $2^{\Theta(k)}$ and the general bound $2^{\Theta(k^2)}$, giving the tight bound $2^{\Theta(\min\{k^2,k+b\})}$ for vertex-disjoint paths in graphs whose crossing number or number of vertex or edge deletions to planarity is at most $b$.

We first state the Grid Lemma in the form used below; its proof is given in the appendix.

\section{The Grid Lemma}\label{sec:interface}

Write $\bag(G)=\tw(G)+1$ for the minimum maximum bag size in a tree decomposition. Each edge has both ends in a bag, and the bags of each vertex form a nonempty subtree. We seek a grid minor whose branch sets are intervals of $F$: after suitable deletions, contracting each interval to a vertex gives a grid. Surfaces may be nonorientable. Their Euler genus is $2-\chi$, where $\chi$ is the Euler characteristic after capping all boundary circles.

Call edges of $F$ \emph{links} and other edges \emph{jumps}. A simple graph on the jumps specifies pairs in \emph{conflict}. A linkage is \emph{admissible} if it uses no such pair.

\begin{lemma}[Grid Lemma]\label{lem:grid}
There are absolute positive integers $a,b$ with the following property. Let $k,h\ge2$ and $\lambda\ge0$ be integers. Suppose that
\begin{enumerate}
\item $F$ is a spanning linkage of at most $k$ paths in $G$ and is the unique admissible linkage for its pairs, and
\item every set of $m$ jumps contains at most $\lambda m$ conflicting pairs.
\end{enumerate}
If $\bag(G)>(k+\lambda+1)^{ak}h^b$, there are $h$ vertex-disjoint oriented subpaths $P_1,\ldots,P_h$ of $F$, called rows, satisfying both conclusions below.
\begin{enumerate}
\item[\textup{(i)}] \textbf{Columns.} Each $P_i$ is partitioned in its chosen direction into nonempty consecutive intervals $I_{i,1},\ldots,I_{i,h}$. For $1\le i<h$ and $1\le j\le h$, there is a jump from $I_{i,j}$ to $I_{i+1,j}$. The $h(h-1)$ jumps can be chosen simultaneously without conflicts.
\item[\textup{(ii)}] \textbf{Order on a surface.} The whole of $F$ embeds in a closed connected surface of Euler genus at most $(k+\lambda+1)^{ak}$. A disk in this surface meets $F$ in exactly one short arc in the interior of each row. In rectangular coordinates on the disk these arcs go from left to right in their chosen directions, in order $P_1,\ldots,P_h$ from top to bottom.
\end{enumerate}
\end{lemma}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.95cm,line cap=round,>=Stealth,font=\small]
\foreach \x/\j in {0/1,2.06/2,4.12/3}{
 \fill[bccBlue!6,rounded corners=3pt] (\x,-.28) rectangle (\x+1.88,2.28);
 \node[above] at (\x+.94,2.3) {$j=\j$};
}
\foreach \y/\i in {2/1,1/2,0/3}{
 \draw[->,bccBlue,very thick] (-.2,\y)--(6.22,\y);
 \node[left] at (-.24,\y) {$P_\i$};
}
\foreach \x/\xx/\y in {.52/.78/2,1.42/1.25/1,3.53/3.23/2,2.49/2.72/1,4.81/4.51/2,5.22/5.64/1}{
 \draw[thick,bccTeal!80!black] (\x,\y)--(\xx,\y-1);
 \fill[ink] (\x,\y) circle(1.65pt);
 \fill[ink] (\xx,\y-1) circle(1.65pt);
}
\node[font=\sffamily\small] at (3,-.72) {(i) Intervals on $F$ and selected jumps};
\begin{scope}[shift={(8.18,0)}]
 \draw[rounded corners=3pt,fill=bccBlue!5,draw=bccGray,thick] (1.54,-.28) rectangle (4.18,2.28);
 \node[above] at (2.86,2.3) {disk};
 \draw[ink,thick] (.54,2) .. controls (-.97,2) and (-.97,0) .. (.54,0);
 \foreach \y/\right in {2/s_1,1/t_2,0/t_1}{
    \draw[ink,thick] (.54,\y)--(5.21,\y);
    \draw[very thick,bccBlue] (1.54,\y)--(4.18,\y);
    \draw[->,very thick,bccBlue] (2.45,\y)--(3.24,\y);
    \fill[ink] (5.21,\y) circle(1.65pt) node[right] {$\right$};
 }
 \fill[ink] (.54,1) circle(1.65pt) node[left] {$s_2$};
 \node[font=\sffamily\small] at (2.72,-.72) {(ii) Order in an embedding of $F$};
\end{scope}
\end{tikzpicture}
\caption{On the left the two jumps in a column may meet $P_2$ in either order. On the right the $s_1$--$t_1$ path traverses $P_1$ against its arrow and $P_3$ with its arrow.}
\label{fig:interface}
\end{figure}

Rows on the same path may point in different directions. Only $F$ must embed, with Euler genus independent of $h$. Keep $F$ and just the chosen jumps. Every linkage in the resulting subgraph is admissible, since the chosen jumps have no conflicts; hence it equals $F$, which is therefore vital in this subgraph. On the rows $P_1,\ldots,P_h$, contracting each $I_{i,j}$ gives an $h\times h$ grid.

\paragraph{Use in the proof.}
Section~\ref{sec:lower} constructs a grid directly and uses neither part. For the upper bound we take $\lambda=0$: Section~\ref{sec:rigid} uses (i) to realize noncrossing matchings, while Section~\ref{sec:bandcount} uses (ii) to count parallel families of chords. To prove Theorem~\ref{th:unique}, Section~\ref{sec:spanning} uses only \textup{(i)}, with $\lambda=6$ and $h=\ell(k)+2$, for graphs in which a linkage exists and every linkage for the same demands spans $V(G)$. The proof starts on page~\pageref{fig:gridmap} in the appendix.
\section{Lower bound from forced crossings}\label{sec:lower}
We start with $O(n)$ demands and $3n^2$ small disks in which crossings are allowed. By opening these disks one at a time, we force $2^{\Omega(n^2)}$ disjoint arcs from bottom to top.

\subsection{Forcing three groups of crossings}\label{sec:devices}
We extend the drawing model of Section~\ref{sec:overview} by placing disjoint movable \emph{inner disks} in the outer disk. Each inner disk has ports in a fixed cyclic order and chords pairing them. As before, we may use any subset of the chords, and disjoint arcs pair the active ports in the space between the disks.

Inside an inner disk two chords cross once if their ends alternate and otherwise miss each other. A crossing is never a vertex. Chords on the outer boundary remain specified only by their ends. All curves are piecewise linear and in general position.

\paragraph{Three copies of one square.}
In $[1/2,n+1/2]^2$ draw the $n$ horizontal and $n$ vertical lines at integer coordinates. For $1-n\le a\le n-1$, add $d$ parallel copies of the diagonal $y=x+a$ at distinct nonzero vertical offsets of magnitude at most $1/8$. Use $d=1,2,3$ in the three squares. At each lattice point a disk of radius $1/4$ contains one horizontal, one vertical and $d$ diagonal strands. This is an inner disk of \emph{type $d$}, with these strands as chords. All $1+2d$ local crossings ($1$ horizontal--vertical, $d$ horizontal--diagonal and $d$ vertical--diagonal) lie in this disk.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,font=\small]
\foreach \d in {1,2,3}{
 \begin{scope}[shift={({5.03*(\d-1)},0)}]
  \draw[bccGray] (-.66,-.66) rectangle (3.30,3.30);
  \begin{scope}
   \clip (-.66,-.66) rectangle (3.30,3.30);
   \foreach \j in {0,1,2}{
     \draw[ink,semithick] (1.32*\j,-.66)--(1.32*\j,3.3) (-.66,1.32*\j)--(3.3,1.32*\j);
   }
   \foreach \p in {-2,...,2}{
    \draw[bccBlue,line width=.58pt] (-1,{-1+1.32*\p+.165})--(4,{4+1.32*\p+.165});
    \ifnum\d>1
     \draw[bccBlue,line width=.58pt] (-1,{-1+1.32*\p-.165})--(4,{4+1.32*\p-.165});
    \fi
    \ifnum\d=3
     \draw[bccBlue,line width=.58pt] (-1,{-1+1.32*\p+.046})--(4,{4+1.32*\p+.046});
    \fi
   }
  \end{scope}
  \foreach \x in {0,1,2}\foreach \y in {0,1,2}{
    \draw[bccRed,thick] (1.32*\x,1.32*\y) circle(.33);
  }
  \node at (1.32,-1.03) {$d=\d$\quad $\the\numexpr1+2*\d\relax$ crossings per disk};
 \end{scope}
}
\end{tikzpicture}
\caption{The three squares for $n=3$. Each red disk contains three pairwise crossing chords, so every drawing needs a horizontal--vertical crossing there.}
\label{fig:devices}
\end{figure}

The ends of each segment form a demand in group $d$. For each square, list the segment ends in their order along its boundary. Place the three boundary lists $U_A,U_B,U_C$ for $d=1,2,3$ in order along the top of a rectangle, with two separating pairs $X\bx,Y\by$. The top reads $U_A,X,U_B,Y,U_C$ and the bottom reads $\bx,\by$, both from left to right. Draw the two separating arcs and put one square in each region, carrying the segment ends to its list in order. Group $d$ contributes $2n+d(2n-1)$ pairs. Together with the two separating pairs, this gives $\sum_{d=1}^{3}\bigl(2n+d(2n-1)\bigr)+2=18n-4$ pairs and no outer chords.

\begin{lemma}\label{lem:assignment}
In every drawing, each inner disk of type $d$ uses all its chords on distinct paths of group $d$. Two paths through the same disk have no crossing elsewhere.
\end{lemma}
\begin{proof}
Demands with alternating ends must cross, by separation in a disk. The segment drawing attains this lower bound and uses every available crossing. Thus precisely the alternating demands cross, once each, with no self-crossings. Every chord is used since each participates in a crossing.

Label paths by their original group and direction. All chords in any one disk belong to a single group, since they are connected by crossings. A triangle of crossings needs all three directions. Thus each disk accounts for at least one horizontal--vertical crossing. There are $3n^2$ such crossings ($n^2$ per group) and $3n^2$ disks, so each disk accounts for exactly one and each group gets $n^2$ disks.

Group $d$ has $n^2(1+2d)$ crossings across its $n^2$ disks, so it needs $1+2d$ crossings per disk on average. Since each disk has $3$, $5$ or $7$ crossings, an average of $3$ forces group $1$ to use only type-$1$ disks, while an average of $7$ forces group $3$ to use only type-$3$ disks. Each group uses $n^2$ disks, so the remaining type-$2$ disks belong to group $2$. In each disk the diagonal chords cross the same two mutually crossing paths, so they all have the third direction. They belong to distinct paths since no crossing repeats. All other pairs of chords in this disk cross here (and hence nowhere else), while any two diagonal chords share a direction and never cross.
\end{proof}

With the crossings assigned to their groups, we next open the inner disks by minimum slits, turning their chords into outer chords.

\subsection{Opening an inner disk}\label{sec:slit}
A gap is an open boundary interval between consecutive ports. Fix a point $x$ in a gap on the outer boundary and a type still present. A \emph{slit} is a simple arc from $x$ to a point in a gap on an inner disk of that type, avoiding all inner disks until reaching that gap. Minimize its number $m$ of transverse intersections with the arcs over all drawings, slits and target disks of this type.

Cutting along a minimum slit inserts $R,E,\overline R$ at $x$. The banks $R,\overline R$ have $m$ ports each and list the intersections from $x$ and in reverse order; between them, $E$ lists the ports of the opened disk. Thus the inserted interval has $2m+|E|$ ports. The disk chords become outer chords, and the $m$ pairs of copied intersections give $m$ new chords. The cut then gives a drawing.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.95cm,y=.83cm,line cap=round,>=Stealth,font=\small]
\draw[ink] (-2.6,0)--(2.6,0);
\foreach \x in {1.15,1.66,2.17}{
 \draw[bccBlue,very thick] (-2.6,\x)--(2.6,\x);}
\draw[bccRed,thick] (0,3.15) circle(.63);
\foreach \x in {-.445,.445}{
 \draw[bccTeal!80!black,thick] (\x,2.705)--(-\x,3.595);
 \draw[ink] (\x,2.705)--(3*\x,2.51)--(2.6*\x/.445,2.51)
             (\x,3.595)--(3*\x,3.79)--(2.6*\x/.445,3.79);
}
\draw[bccTeal!80!black,thick] (-.607,3.32)--(.607,3.32);
\draw[ink] (-.607,3.32)--(-2.6,3.32) (.607,3.32)--(2.6,3.32);
\draw[bccRed,very thick,dashed,->] (0,.03)--(0,2.51);
\node[below] at (0,0) {$x$};
\draw[->,thick,ink] (2.96,2)--node[above,font=\footnotesize]{open} (4.25,2);
\begin{scope}[shift={(8.85,2.72)}]
 \draw[ink] (-3.65,0)--(3.65,0);
 \foreach \x in {1.6,2.25,2.9}{
   \draw[bccBlue,very thick] (-\x,0) .. controls (-\x,{-1.08*\x}) and (\x,{-1.08*\x}) .. (\x,0);
   \foreach \s in {-1,1}{
    \draw[bccBlue,thick] (\s*\x,0)--(\s*\x,.57);
    \fill[ink] (\s*\x,0) circle(1.7pt);}
 }
 \foreach \x in {-1.1,-.66,-.22}{
   \draw[bccTeal!80!black,very thick] (\x,0).. controls (\x,-1) and ({\x+1.32},-1)..({\x+1.32},0);
 }
 \foreach \x in {-1.1,-.66,-.22,.22,.66,1.1}{
   \draw[ink] (\x,0)--(\x,.57);
   \fill[ink] (\x,0) circle(1.7pt);
 }
 \node at (0,.93) {$E$};
 \node at (-2.25,.93) {$R$};
 \node at (2.25,.93) {$\overline R$};
\end{scope}
\end{tikzpicture}
\caption{Opening a disk. The three blue chords restore the slit when drawn as nested arcs around the disk. The three green chords cross in pairs inside it.}
\label{fig:slit}
\end{figure}

\paragraph{Forcing every copy.}
Start from \emph{any} new drawing. We glue a disk to the inserted interval, restore the inner disk, extend the used ends of $E$ to it and draw the used copy pairs as nested arcs around it. A slit to this disk crosses one nested arc for each used copy pair. There are $m$ copy pairs, so it has at most $m$ crossings; by minimality of $m$, it has exactly $m$. Thus every copy pair is used, and cutting along this minimum slit recovers the new drawing.

Repeating the restoration backwards recovers an initial drawing. Thus every port is used at every stage, and Lemma~\ref{lem:assignment} still applies to the restored paths.

\subsection{The bottom edge after a cut}\label{sec:transfer}
We now open the inner disks in turn across the three groups and follow the bottom ports using traces. A \emph{trace} follows a path from one outer port to the next, continuing through inner disks. By restoration, each trace is simple and visits each inner disk at most once.

Let $q_t$ count the bottom ports after $t$ openings, with $q_{-1}=1$ and $q_0=2$. Put $q=q_t$ and $s=q_{t-1}$. Write $A,B,C$ for the three disk types in their current order. We maintain the following properties in every drawing.
\begin{itemize}
\item The $q$ bottom traces are pairwise disjoint and end on top.
\item The first trace $L$ from the left and the $s$th trace $S$ from the right are our \emph{separators}. Both avoid the inner disks and have fixed top ends.
\item Write $U$ for the rightmost trace. The four regions cut out by $L,S,U$ contain, from left to right, $A$, $B$, no inner disks, and $C$. All of the last $s$ traces avoid the inner disks. If $s=1$ then $S=U$.
\end{itemize}
Initially Lemma~\ref{lem:assignment} keeps the two separating demands out of every disk. Each disk lies with its own group of paths, giving these properties with $q=2$ and $s=1$.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.84cm,font=\small,line cap=round,>=Stealth]
\def\dotp#1#2{\fill[ink](#1,#2)circle(1.5pt);}
\fill[bccTeal!9] (0,0) rectangle (3.1,2.7);
\fill[bccBlue!4] (3.1,0) rectangle (8.5,2.7);
\fill[bccRed!7] (10,0) rectangle (13.3,2.7);
\draw[ink,thick] (0,0) rectangle (13.3,2.7);
\foreach \x in {3.1,8.5}{
\draw[bccTeal!80!black,very thick](\x,0)--(\x,2.7);
\dotp{\x}{0}\dotp{\x}{2.7}
}
\draw[bccBlue,thick](10,0)--(10,2.7);\dotp{10}{0}\dotp{10}{2.7}
\foreach \j in {1,...,10}{
\pgfmathsetmacro\x{4.45+\j*.33}
\draw[bccBlue,thick](\x,0)--(\x,.83) (\x,1.88)--(\x,2.7);
\dotp{\x}{0}\dotp{\x}{2.7}}
\draw[bccGray,densely dashed,rounded corners=2.5pt] (4.58,.83) rectangle (7.99,1.88);
\node[font=\footnotesize] at (6.285,1.36){disjoint traces};
\foreach \x/\l in {1.25/A,3.83/B,12.82/C}\node at (\x,1.38){$\l$};
\draw[bccRed,very thick,dashed,->,rounded corners=5pt](2.24,2.69)--(2.24,2.21)--(4.38,.39)--(8.03,.39)--(10.56,1.32)--(11.43,1.32);
\node[above,bccRed] at (2.24,2.7){$x$};
\draw[ink,fill=white] (11.85,1.32) circle(.42);
\foreach \t/\u in {22/202,76/256,140/308}{
\draw[bccBlue,thick] ({11.85+.42*cos(\t)},{1.32+.42*sin(\t)})--({11.85+.42*cos(\u)},{1.32+.42*sin(\u)});
\foreach \r in {\t,\u}\draw[ink] ({11.85+.42*cos(\r)},{1.32+.42*sin(\r)})--({11.85+.77*cos(\r)},{1.32+.77*sin(\r)});}
\foreach \x/\id in {3.1/L,8.5/S,10/U}\node[above] at (\x,2.7){$\id$};
\node[above] at (9.25,2.7){\scriptsize $s=2$};
\draw[<->,bccBlue,thin] (3.1,-.46)--node[fill=white]{$q_t=13$}(10,-.46);
\begin{scope}[shift={(0,-3.33)}]
\fill[bccBlue!4](0,0) rectangle (3.05,1.80);
\fill[bccRed!7](3.05,0) rectangle (8,1.80);
\fill[bccTeal!9](11.96,0) rectangle (13.3,1.80);
\draw[ink,thick](0,0) rectangle (13.3,1.80);
\foreach \x/\clr in {3.05/bccTeal!80!black,3.65/bccBlue}{
\draw[\clr,very thick](\x,0)--(\x,1.80);\dotp{\x}{0}\dotp{\x}{1.80}}
\foreach \j in {0,...,12}{
\pgfmathsetmacro\x{8+\j*.33}
\ifnum\j<1\def\clr{bccTeal!80!black}\else\def\clr{bccBlue}\fi
\draw[\clr,thick](\x,0)--(\x,1.80);\dotp{\x}{0}\dotp{\x}{1.80}}
\foreach \x in {4.9,5.25,5.6,5.95,6.3,6.65}{
\draw[ink](\x,0)--(\x,.5);\dotp{\x}{0}}
\foreach \x/\l in {1.5/B,5.8/C,12.67/A}\node at (\x,1){$\l$};
\node[above] at (3.05,1.8){\footnotesize upper $S$};
\node[above] at (8,1.8){\footnotesize lower $U$};
\node[above] at (11.96,1.8){\footnotesize lower $L$};
\node[below] at (3.35,-.06){$\overline R$ \ $(s=2)$};
\node[below] at (5.8,-.06){$E$};
\node[below] at (9.95,-.06){$R$ \ $(q=13)$};
\end{scope}
\end{tikzpicture}
\caption{The green separators change from $L,S$ to the upper part of $S$ and the lower part of $U$. Here the minimum slit has $m=q=13$ crossings, so the new bottom has $2+6+13=21$ ports. The colors track the order of the three disk types. Only the relevant arcs are shown.}
\label{fig:separators}
\end{figure}

\begin{lemma}\label{lem:transfer}
If $C$ is nonempty, open one of its disks by a minimum slit starting at a point $x$ in the gap just before the top end of the first separator. The properties persist in order $B,C,A$, with
\[
q_{t+1}\ge q_t+q_{t-1}.
\]
\end{lemma}
\begin{proof}
Starting from an arbitrary drawing after the cut, we glue the slit back as in Section~\ref{sec:slit}. The recovered slit is minimum, and the restored drawing satisfies all three properties, so we can follow the four regions through the cut.

\subhead{The first $q$ crossings}
We stop at the last crossing of the slit with $U$. Every bottom trace separates the starting point $x$ from $C$. Conversely, we can reach the stopping point with just $q$ crossings: follow $L$ down on its left, pass along the bottom just above the ports and go up just left of $U$ to cross it at that point. This narrow detour misses the rest of the slit, which stays to the right of $U$. Minimality therefore forces the slit to cross exactly the $q$ bottom traces up to this point, once each from left to right.

Between $L$ and $U$ the slit and the bottom enclose the lower portions of the $q$ traces. No other trace enters, since there are no other bottom ports or slit crossings there. An inner disk here would force two bottom traces to cross by Lemma~\ref{lem:assignment}. The small region bounded by $x$, the top end of $L$ and the first crossing is also free of disks, since no trace enters it: the boundary segment has no port, and the slit has no earlier crossing.

\subhead{Reading the new bottom}
Number both banks from $x$, with $R$ on the side of the old bottom. Since $m\ge q\ge s$, we can read from port $q-s+1$ of $\overline R$ through $E$ to port 1 of $R$ (ports $q-s+1,\ldots,m$ of $\overline R$, then $E$, then ports $m,\ldots,1$ of $R$; see Figure~\ref{fig:separators}). The first $s$ ports (ports $q-s+1,\ldots,q$ of $\overline R$) continue up the old traces from $S$ through $U$. The final $q$ ports (ports $q,\ldots,1$ of $R$) continue down the old traces from $U$ back to $L$. Their old bottom ends now lie on top. The part of $\overline R$ on the new bottom contributes $m-q+s$ ports, and $R$ contributes $m$. Hence $q_{t+1}=(m-q+s)+|E|+m=s+|E|+q+2(m-q)\ge s+q$. Between the first $s$ and the last $q$ ports are $|E|+2(m-q)$ ports: the ports of $E$ and the copies of the $m-q$ later slit crossings. For an opened disk of type $d$, its $d+2$ chords have $|E|=2(d+2)\in\{6,8,10\}$ ends.

The new first separator is the upper part of $S$. The new second separator, $q$th from the right, is the lower part of $U$. Their top ends are fixed. The region between $L$ and $S$ above the slit, containing all of $B$, now lies left of the first separator. The remaining disks of $C$ lie between the separators. The last $q$ traces enclose no disks between them, and $A$ lies beyond the last one.

\subhead{The intervening ports}
Right of $U$, the slit cannot revisit a face of the complement of the arcs and inner disks, since it could shortcut within that face. Moreover, it stops in the first face touching a disk, as every disk there is eligible. It cannot cross an arc incident with a disk, since the face just before that crossing would already touch the disk. Indeed, following the side of the arc bordering that face to its disk end reaches a gap on the disk boundary. The slit could stop there without crossing the arc. Therefore all $m-q$ crossings after the first $q$ cut distinct arcs with both ends on the old top, giving $2(m-q)$ disjoint portions to the new top.

Every trace through the opened disk stays right of $U$, so it misses the initial slit segment. Each of its arcs outside the disks has an end on a disk, so it misses the rest of the slit too. Since the trace visits the opened disk just once, cutting it there gives two portions to the new top. Distinct traces through that disk have no other crossing by Lemma~\ref{lem:assignment}, and the intervening portions also miss the first $s$ and last $q$ traces, which avoid every disk. This proves all three properties.
\end{proof}

\subsection{Inserting the grid}\label{sec:finishlower}
\noindent\emph{\textbf{Proof of the lower bound in Theorem~\ref{th:main}.}}\quad
Apply Lemma~\ref{lem:transfer} $3n^2$ times, targeting groups $3,1,2$ cyclically. After $3j$ openings, each group has $n^2-j$ disks left. Thus every step is possible for $0\le j<n^2$, and no disks remain after $3n^2$ openings. Since $q_t$ is nondecreasing and $q_0=2$, the recurrence gives $q_{t+1}\ge2q_{t-1}$. In particular, $q_{2j}\ge2^j q_0$, so the final bottom has $h=q_{3n^2}\ge q_{2\lfloor3n^2/2\rfloor}\ge2^{\lfloor3n^2/2\rfloor}$ ports. In every drawing all $h$ connect to the top. We need no information about which top ports they reach.

\subhead{From a drawing to a graph}
Fix one final drawing. Make each port a vertex, keep the chords and replace each arc with both ends on top by an edge. Such an arc cannot duplicate a chord since they would form a cycle. Put an $h\times h$ grid along the bottom. For each bottom-to-top arc join each of its ports by an edge to the corresponding end of its column (Figure~\ref{fig:insert}). Following the columns gives a linkage spanning the graph.

To keep the maximum degree at most three, split each grid vertex into two adjacent vertices joined by a split edge. Give the upper and left edges to the first vertex and the lower and right edges to the second, whenever present, treating top and bottom attachments as upper and lower edges respectively. Each column now uses the split edge at every vertex (Figure~\ref{fig:insert}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.81cm,>=Stealth,line cap=round,font=\small]
\foreach \i in {0,1}{
\begin{scope}[shift={({7.85*\i},0)}]
\fill[bccBlue!3] (0,0) rectangle (5.4,3.5);
\draw[ink,thick] (0,0) rectangle (5.4,3.5);
\ifnum\i=1
\fill[bccTeal!20,rounded corners=2pt] (.49,1.13) rectangle (4.91,1.57);
\foreach \y in {.6,1.35,2.1,2.85}
  \draw[ink,semithick] (.75,\y)--(4.65,\y);
\fi
\foreach \x in {.75,2.05,3.35,4.65}{
  \draw[bccBlue,very thick] (\x,0)--(\x,3.5);
  \foreach \y in {0,3.5}\fill[ink] (\x,\y) circle(2.1pt);
  \ifnum\i=1
  \foreach \y in {.6,1.35,2.1,2.85}\fill[bccBlue!60!black] (\x,\y) circle(1.8pt);
  \fi}
\draw[bccBlue,very thick] (2.37,3.5) .. controls +(0,-.68) and +(0,-.68) .. (3.03,3.5);
\foreach \x in {2.37,3.03}\fill[ink] (\x,3.5) circle(2.1pt);
\end{scope}}
\draw[ink,->,thick] (5.72,1.75)--node[above]{insert} (7.53,1.75);
\end{tikzpicture}
\par\smallskip
\begin{tikzpicture}[x=.94cm,y=.78cm,>=Stealth,line cap=round,font=\small]
  \draw (-.75,0)--(.75,0) (0,.8)--(0,-.8);
  \fill (0,0) circle(1.9pt);
  \draw[->] (1.05,0)--node[above]{split}(2.55,0);
  \draw (2.85,0)--(5.05,0) (3.56,.8)--(3.56,0) (4.34,0)--(4.34,-.8);
  \draw[very thick] (3.56,0)--(4.34,0);
  \fill (3.56,0) circle(1.9pt) (4.34,0) circle(1.9pt);
  \draw[->] (5.4,0)--node[above]{one row}(7.42,0);
  \draw (7.8,0)--(12.7,0);
  \foreach \x in {7.8,9.2,10.6,12.0}{
    \draw[very thick] (\x,.8)--(\x,0)--++(.7,0)--++(0,-.8);
    \fill (\x,0) circle(1.9pt) (\x+.7,0) circle(1.9pt);
  }
\end{tikzpicture}
\caption{The grid occupies a strip along the bottom. Its columns need not lead to consecutive top ports. Every bottom-to-top path must meet the shaded row. Below, the split edges give the unique perfect matching of each row by horizontal edges once all vertical edges are used.}
\label{fig:insert}
\end{figure}

\subhead{Forcing every column}
Any linkage for the same pairs gives a disk drawing. Indeed, each used nonterminal port uses both incident edges, and the portions through the grid pair their ports without crossings inside the bottom strip, disjoint from the top-to-top edges; hence the whole interior embeds planarly in the disk. Thus all ports are used and $h$ disjoint paths cross the grid from bottom to top. Between successive rows the $h$ vertical edges separate the bottom of the strip from the top, so the $h$ disjoint crossing paths use all of them. The same holds for the top and bottom attachments. Thus all $2h$ vertices of each row lie on the linkage. Each is a nonterminal incident with exactly one such vertical edge, so it also needs one horizontal edge. These edges form a perfect matching of the row. Its leftmost vertex forces the first pair, then the next pair is forced, and so on. This gives precisely the split edges and forces all columns. All other edges are forced at the ports, proving vitality.

\subhead{One crossing per edge}
Identify the complementary region on the sphere with a closed round disk, preserving the cyclic order of the outer ports along its circular boundary. Draw each outer chord as a straight segment between its ports, slightly perturbing the port positions along the circle so that the segments are in general position (with no three meeting at a point). Two segments then cross exactly once if their ends alternate and are disjoint otherwise. Each opening inserted $R,E,\overline R$ in a single gap of the previous boundary. Both ends of every earlier chord lie outside this interval, so no new chord alternates with an earlier one. The chords joining $R$ to $\overline R$ are nested around $E$ and do not alternate with each other or with the chords of $E$. Thus the only crossings occur within the lists $E$. Since the cyclic order of each disk is preserved, a disk of type $d$ contributes $1+2d$ crossings, for a total of $(3+5+7)n^2=15n^2$. These outer chords remain inside the complementary disk and avoid the interior of the original disk.

Subdivide each chord between successive crossings on it, so a chord with $r\ge2$ crossings receives $r-1$ new vertices and becomes a path of $r$ edges with one crossing each. Every chord is used, so the new vertices lie on the linkage. Any linkage for the same demands either traverses an entire subdivided chord or omits its internal vertices, which are nonterminals of degree two. Suppressing them gives a linkage in the previous graph, which must be the original linkage by vitality. Thus the linkage remains vital. The resulting graph is $1$-planar (each edge is crossed at most once in this spherical drawing, and hence in a planar projection), has maximum degree three, and has all terminals of degree one.

\subhead{Treewidth}
Contracting the split edges in the strip gives the original $h\times h$ grid as a minor. The unions of a row and a column pairwise meet, so their subtrees in any tree decomposition share a bag by the Helly property. Each grid vertex belongs to one row and one column, so any set of fewer than $h$ vertices misses a row and a column, and hence their union. Thus the grid has treewidth at least $h-1$. Taking $n=\lfloor k/18\rfloor$ (so $18n-4\le k$) gives $h\ge 2^{\lfloor3n^2/2\rfloor}$ and proves $\ell(k)\ge 2^{\Omega(k^2)}$.\hfill$\square$

\section{Upper bound from the Grid Lemma}\label{sec:upper}
Let $F$ be vital with at most $k$ paths, $k,h\ge2$. Put $H=4h^2$. If $\bag(G)>(k+1)^{ak}H^b$, Lemma~\ref{lem:grid} with $\lambda=0$ gives $H$ rows and $H$ columns. Keep the first $h$ rows and all $H$ columns.

We use these rows to test disk drawings. First, the columns from Lemma~\ref{lem:grid}(i) let us show that uniqueness forces one particular drawing in the disk. We then draw the demands with few arcs on a surface built from the exterior connections, and compare the drawings to bound $h$.

Put a port at each end of each row (Figure~\ref{fig:signed-visits}). Follow each path of $F$ from one terminal to the other, listing the rows it visits. A visit may go in either direction along the row.

Each of the $p\le k$ nonempty lists gives one demand. Its terminals are the first entry and last exit. A chord from each exit to the next entry represents the intervening portion of $F$. Thus the straight matching gives a drawing using every chord.

\subsection{One jump per column}\label{sec:rigid}
\begin{lemma}\label{lem:rigid}
Every disk drawing uses all chords and the straight matching.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:grid}(i). Grow a path from each active left port, marking its end with a token. With one jump in a fresh column (Figure~\ref{fig:tokens}) we can \emph{slide} a token to a vacant neighboring row or \emph{join} two neighboring tokens and remove both. All other tokens advance along their rows. Consecutive column intervals keep the paths disjoint, regardless of the order of jump ends inside each interval.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.94cm,y=.71cm,font=\small,line cap=round]
\foreach \x/\op in {1.5/Slide,4.25/Join,7/Slide,9.75/Slide}{
   \fill[bccBlue!5,rounded corners=3pt] (\x-1.19,-.28) rectangle (\x+1.19,3.28);
   \node[above,font=\sffamily\small] at (\x,3.28) {\op};
}
\foreach \y in {0,1,2,3}{
  \draw[bccGray] (-.42,\y)--(11.67,\y);
  \node[left] at (-.48,\y) {$\the\numexpr4-\y\relax$};
}
\foreach \x/\y in {2.15/0,.8/1,4.78/0,3.56/2,6.28/1,7.45/2,9.23/0,10.15/2}
  \draw[bccGray,densely dashed] (\x,\y)--(\x,\y+1);
\draw[very thick,bccTeal!87!black] (-.42,3)--(1.5,3)--(1.5,2)--(4.25,2)--(4.25,1)--(-.42,1);
\draw[very thick,bccBlue] (-.42,0)--(7,0)--(7,1)--(9.75,1)--(9.75,2)--(11.67,2);
\foreach \x/\y in {-.42/3,1.5/3,1.5/2,4.25/2,4.25/1,-.42/1}
   \fill[bccTeal!87!black] (\x,\y) circle(2.0pt);
\foreach \x/\y in {-.42/0,7/0,7/1,9.75/1,9.75/2,11.67/2}
   \fill[bccBlue] (\x,\y) circle(2.0pt);
\end{tikzpicture}
\caption{The first two columns join the tokens from rows 1 and 3. Each subsequent column moves the remaining token up by one row. Dashed jumps are unused.}
\label{fig:tokens}
\end{figure}

Process the pairs on the left from the inside out. No token lies between the two to be joined, so slide one towards the other until they are neighbors and join them. Move the remaining $j$ tokens in order, from top to bottom, to rows $1,\dots,j$. Each join with its slides (at most $h-2$ slides and one join) or move to a final row (at most $h-1$ slides) takes at most $h$ steps. Each join removes two tokens, and initially there are at most $h$ tokens, so $2(\text{number of joins})+j\le h$. Moving the remaining $j$ tokens to their final rows therefore gives at most $(h-j)/2+j\le h$ such operations.

Repeat from the right with columns in reverse order. The pairs with one port on each side, called \emph{through pairs}, match in order by noncrossing. Finish them along their common rows. Each side uses at most $h^2$ columns. Since $H=4h^2>2h^2+2$ for $h\ge2$, the two plans leave a column in the middle as well as room to avoid jumps at both extremes. Restore the portions represented by the chosen chords, the portions from the terminals to the first and last rows visited and the paths missing the rows. Any jump gives a different linkage. Without jumps, only the full paths of $F$ join their prescribed pairs.
\end{proof}

\subsection{Counting bands on a surface}\label{sec:bandcount}
Forcing the straight matching rules out chords between consecutive ports and lets us group the remaining chords into parallel families. Indeed, if a chord joined consecutive ports, we could omit it and replace its two rows by a single arc following them and rounding the empty boundary gap. This would contradict Lemma~\ref{lem:rigid}.

Two chord ends are \emph{parallel} if they are consecutive ports and so are their mates. Partition the chord ends into maximal blocks of parallel neighbors, allowing singletons. Taking mates pairs the blocks. Indeed each block is a path in the boundary order since there are terminals. A block paired with itself would have a fixed port or a chord joining consecutive ports. The chords between two paired blocks form a \emph{band}. Write $r$ for the number of bands and $m_i$ for the \emph{capacity} of band $i$, the number of chords it contains. Counting the $2h$ ports ($2p$ terminals and $2\sum_{i=1}^r m_i$ chord ends) gives
\begin{equation}\label{eq:count}
                         h=p+\sum_{i=1}^r m_i.
\end{equation}

We select whole bands and, for each selected band, attach either one strip per chord or one strip carrying all its chords in parallel. Strips may twist. The two long sides of a strip follow its two outermost chords, possibly the same chord. Unselected chords are \emph{free}, and their ends and the terminals remain on the boundary.

\begin{lemma}\label{lem:euler}
Let $\gamma$ be the Euler genus of the resulting surface. Let $u$ count the boundary circles containing a terminal, a free chord end paired to another circle, or two alternating free chords. The number of selected bands is at most $3\gamma+2u$.
\end{lemma}
\begin{proof}
If $s=0$, the claimed bound is immediate. Suppose $s>0$ bands are represented by $m$ strips. The initial disk has Euler characteristic $1$, and each strip lowers it by one. Capping each boundary circle increases the Euler characteristic by one, giving $2-\gamma$; hence there are $(2-\gamma)-(1-m)=m+1-\gamma$ boundary circles. Count a circle's degree by the strip sides on it. The degrees are positive and sum to $2m$ because each strip has two long sides.

\subhead{Noncrossing free chords}
Consider a circle not counted by $u$. If it has ports, they form a noncrossing matching. At least two gaps between consecutive ports have paired ends, counting both gaps for a single chord. Indeed, on each side of a chord take an innermost pair, using the chord itself on an empty side. Each of the two gaps traverses at least two strip sides (Figure~\ref{fig:holes}). With none, the chord would join consecutive ports of the disk. With one, it would belong to the band of the chord along that side, although it is free. Thus the degree is at least four.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round]
\begin{scope}
 \foreach \y in {-.67,.67}{
  \fill[bccTeal!14] (-1.62,\y-.15) rectangle (1.62,\y+.15);
  \draw[bccTeal,thick] (-1.62,\y)--(1.62,\y);
  \foreach \x in {-1.62,1.62}\fill[ink] (\x,\y) circle (1.75pt);
 }
 \foreach \x in {-1.62,1.62}\draw[ink] (\x,-1.05)--(\x,1.05);
 \draw[ink,thick] (-1.62,-.52) rectangle (1.62,.52);
 \node[ink] at (0,0) {empty};
 \node[below] at (0,-1.07) {Degree two};
\end{scope}
\foreach \x in {5.08,10.12}{
 \filldraw[draw=ink,fill=bccGray!5,thick] (\x,0) ellipse (1.56 and 1.01);
}
\begin{scope}[shift={(5.08,0)}]
 \foreach \x/\y in {-.83/.855,0/1.01,.83/.855}{
   \draw[bccBlue,very thick] (\x,-\y)--(\x,\y);
   \foreach \o in {-1,1}\fill[ink] (\x,\o*\y) circle(1.9pt);
 }
 \foreach \a/\b in {58/-58,122/238}
   \draw[bccRed,line width=1.6pt] ({1.56*cos(\a)},{1.01*sin(\a)}) arc[start angle=\a,end angle=\b,x radius=1.56,y radius=1.01];
 \node[below] at (0,-1.07) {Two gaps};
\end{scope}
\begin{scope}[shift={(10.12,0)}]
 \draw[bccBlue,very thick] (-1.103,-.714)--(1.103,.714);
 \draw[bccBlue,very thick,preaction={draw=white,line width=4pt}] (-1.103,.714)--(1.103,-.714);
 \foreach \x in {-1.103,1.103}\foreach \y in {-.714,.714}\fill[ink] (\x,\y) circle(1.9pt);
 \node[below] at (0,-1.07) {Alternating chords};
\end{scope}
\end{tikzpicture}
\caption{An empty circle of degree two, a noncrossing matching and an alternating pair. In the middle each red gap must contain at least two strip sides.}
\label{fig:holes}
\end{figure}

\subhead{Circles without ports}
An empty circle cannot have degree one, as the chord along its only strip side would join consecutive ports of the disk. At degree two it runs between two distinct strips, since using both sides of one strip would exhaust the disk boundary containing the terminals (an empty circle has no ports). Its two empty gaps make the chords along the two sides neighbors in one band. Each such adjacency uses both gaps and counts once. Thus a band of $j$ strips contributes at most $j-1$ such circles. Summing over the $s$ selected bands gives $\sum(j-1)=\sum j-s=m-s$, since they contain $m$ strips in total.

Counting three sides per circle, with deficits of at most two on the $u$ circles and one on each empty circle of degree two, gives
\[
2m\ge 3(m+1-\gamma)-2u-(m-s)=2m+3-3\gamma-2u+s.
\]
Cancelling $2m$ gives $s\le 3\gamma+2u-3\le 3\gamma+2u$.
\end{proof}

\paragraph{Count all bands.}
Use Lemma~\ref{lem:grid}(ii). Since $H=4h^2>h$, we can trim its disk between rows $h$ and $h+1$, shorten each of the $h$ rows to its passage through the disk and extend the exterior connections along the portions removed from the rows. All chords are now disjoint outside the disk. Thicken each chord to a strip, so all $r$ bands are selected and the number of strips is $m=\sum_{i=1}^{r}m_i=h-p$. The resulting surface has $\gamma\le(k+1)^{ak}$. Since there are no free chords, only circles with terminals count towards $u$, so $u\le2p\le2k$. Lemma~\ref{lem:euler} gives
\begin{equation}\label{eq:nbands}
                         r\le 3(k+1)^{ak}+4k .
\end{equation}

\subsection{Drawing the demands with few arcs}\label{sec:large}
Since $r$ may be exponential in $k$, cutting strips for all bands would give too large a bound. Instead, we select the $s=\min\{r,24k^2\}$ largest bands, breaking ties arbitrarily, and attach one strip per selected band carrying its chords in parallel. We will draw the $p$ demands on this surface with at most $p+k^2$ arcs.

In a \emph{surface drawing}, disjoint arcs on the surface and a subset of the free chords form the demanded paths. Each free chord used splits one path. Thus, if the drawing has $K$ arcs, it uses exactly $K-p$ free chords. The \emph{straight drawing} follows the straight matching and all chords, continuing through the strips. If $s=r$, this drawing has $K=p$, so we may assume that $s=24k^2<r$.

\subhead{Draw first, then resolve the crossings}
By the classification of surfaces, the surface is a sphere with holes and either $\gamma/2$ handles or $\gamma$ crosscaps, where $\gamma$ is its Euler genus. We may position the holes as we wish, keeping the cyclic order on each boundary circle. Free chords are specified only by their ends. We will draw straight segments in a disk and spend at most two free chords per crossing.

We join two boundary circles if a free chord runs between them, and two-color a spanning forest of this graph, including isolated vertices. Since $p$ demands have $2p$ terminals, at least $u-2p$ of the $u$ circles of Lemma~\ref{lem:euler} are terminal-free. Among these terminal-free circles, we reserve those in the more numerous of the two colors, obtaining at least $(u-2p)/2$ reserved circles.

Each reserved circle isolated in this graph carries two alternating free chords. For each other reserved circle, we choose one incident forest edge and mark the opposite end of its chord. All marks are on unreserved circles, even when several are on the same circle.

We place the holes carrying terminals or marks just outside a round disk, each meeting its rim in a separate interval containing its terminals and marks in order, and draw the $p$ demand segments inside the disk in general position. Since two segments cross at most once, there are at most $\binom p2$ crossings to resolve. In each of the $2p$ gaps between consecutive terminals, we pair the marks consecutively, leaving at most one unpaired per gap. Joining each pair by a short arc just inside the rim, disjoint from the segments and the other arcs, connects the corresponding reserved circles through the two chosen chords (Figure~\ref{fig:resolve}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,font=\small,>=Stealth,
  strand/.style={draw=bccBlue,line width=1.25pt},
  free/.style={draw=bccRed,thick,densely dashed},
  hole/.style={draw=ink,fill=white,thick}]
\draw[bccGray] (0,0)circle(1.27);
\draw[hole](0,0)circle(.63);
\foreach \a in {0,90,180,270}{
\draw[strand] (\a:.63)--(\a:1.27);
\fill[ink](\a:.63)circle(1.9pt);}
\draw[free](-.63,0)--(.63,0) (0,-.63)--(0,.63);
\node at (0,-1.65) {one reserved circle};
\draw[bccGray!55] (2.35,-1.88)--(2.35,1.40);
\begin{scope}[shift={(5.18,0)}]
\draw[bccGray] (0,0)circle(1.27);
\draw[strand] (0,1.27)--(0,-1.27) (-1.27,0)--(-1.01,0) (1.27,0)--(1.01,0);
\foreach \x in {-.65,.65}{
\draw[hole](\x,0)circle(.36);
}
\foreach \x in {-1.01,1.01}\fill[ink](\x,0)circle(1.9pt);
\draw[free](-1.01,0) ..controls (-1.01,1.87) and (1.88,1.70).. (3.36,.86);
\draw[free](1.01,0) ..controls (1.98,-1.05) and (5.30,-.45).. (4.86,.86);
\draw[ink,thick](2.42,.86)--(5.80,.86);
\draw[bccTeal!85!black,line width=1.6pt](3.36,.86)..controls (3.6,.20) and (4.60,.20)..(4.86,.86);
\foreach \x in {3.36,4.86}\fill[ink](\x,.86)circle(2pt);
\node at (4.20,1.25){rim};
\node[bccTeal!85!black] at (3.71,.035) {short arc};
\node at (0,-1.65) {two reserved circles};
\node[align=center] at (4.05,-1.36){two marks in one\\gap between terminals};
\end{scope}
\end{tikzpicture}
\caption{Two ways to resolve a crossing. Blue segments are parts of the demands. Dashed lines denote free chords. On the right the horizontal strand uses two chords and the green arc.}
\label{fig:resolve}
\end{figure}

\subhead{Resolving one crossing}
Work in disjoint small disks around the crossings. Each of the following suffices for one disk.
\begin{itemize}
\item With a handle, pass one strand over the other. With a crosscap, use two disjoint fibers of a M\"obius band. The half-twist makes their ends alternate.
\item Place a hole with two alternating chords in the disk. Join the four strand ends to the chord ends in cyclic order (alternation reconnects both). Either orientation of the hole works.
\item Place two holes connected as above on opposite sides of one strand. Keep that strand intact and route the other through the connection.
\end{itemize}
Discard the at most $2p$ reserved circles with unpaired marks, leaving at least $(u-2p)/2-2p=(u-6p)/2$ circles. Every remaining circle works alone or belongs to a pair, so these circles resolve at least $(u-6p)/4$ crossings. The $\gamma/2$ handles or $\gamma$ crosscaps resolve at least $\gamma/2$ crossings. Since $s\le3\gamma+2u\le4\gamma+2u$, the available resources resolve at least
\[
 \frac{\gamma}{2}+\frac{u-6p}{4}
 =\frac{4\gamma+2u-12p}{8}
 \ \ge\ \frac{s-12p}{8}\ \ge\ \binom p2
\]
crossings. This covers all crossings (as $s=24k^2$ and $p\le k$ give $(s-12p)/8\ge 3k^2-3k/2\ge\binom p2$). Use only the assigned connections and place unused holes, handles and crosscaps outside the disk. We obtain $K\le p+2\binom p2=p^2\le p+k^2$.

\subsection{Cutting the largest bands}\label{sec:slack}
To bound $h$ from this surface drawing, we cut the strips until a disk drawing remains. Arcs in a surface drawing may traverse a strip arbitrarily often. A \emph{co-core} cuts across a strip, meeting each of its chords once (Figure~\ref{fig:band}). Cutting along all co-cores leaves the original disk with a short collar at each attachment.

\begin{lemma}\label{lem:cut}
If the surface for the $s$ largest bands admits a drawing with $K$ arcs, then
\[
h\le (r+1)6^s K .
\]
\end{lemma}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.95cm,y=.8cm,font=\small,line cap=round,>=Stealth]
 \foreach \x in {0,6.6}{
  \begin{scope}[shift={(\x,0)}]
    \fill[bccTeal!7] (0,0) rectangle (5,1.7);
    \draw[ink,thick] (0,0)--(5,0) (0,1.7)--(5,1.7);
    \draw[bccGray,densely dotted] (0,0)--(0,1.7) (5,0)--(5,1.7);
    \foreach \y in {.34,.68,1.02,1.36}{
       \draw[bccGray,densely dashed] (0,\y)--(5,\y);
       \fill[ink] (0,\y) circle(1.8pt) (5,\y) circle(1.8pt);
    }
  \end{scope}
 }
 \foreach \y in {.34,.68,1.02,1.36} \draw[bccTeal,line width=1pt] (.04,\y)--(4.96,\y);
 \draw[bccRed,thick,dashed] (2.5,0)--(2.5,1.7) node[above] {co-core};
 \node[below] at (2.5,0) {four available chords};
 \foreach \y in {.34,1.02} \draw[bccBlue,line width=1.35pt] (6.65,\y)--(11.55,\y);
 \draw[bccRed,thick,dashed] (9.1,0)--(9.1,1.7) node[above] {two crossings};
 \foreach \y in {.34,1.02} \fill[bccRed] (9.1,\y) circle(2.3pt);
  \node[below] at (9.1,0) {two unused positions};
 \draw[->,ink,thick] (5.38,.85)--(6.22,.85);
\end{tikzpicture}
\caption{A band of capacity four. After cutting across it, two crossings can be assigned to any two positions where chords meet the co-core in matching order. The short sides are the attachments to the disk.}
\label{fig:band}
\end{figure}

\begin{proof}
If $s=0$, Lemma~\ref{lem:rigid} gives $h=K$. Otherwise cut strips in order of nondecreasing capacity. Start with the given drawing. As soon as a cut reaches or exceeds its band capacity, make all bands cut so far free and return to the straight drawing.

\subhead{One round}
Start with $L$ arcs and at least one strip. Cut until the first co-core with at least as many crossings as the capacity of its band. Each co-core is nonseparating since even cutting all strips leaves a disk. Choose its ends away from the arcs.

Before each cut, \citet[Theorem~2.6]{journal:geelen:JCTB:18} gives a homeomorphism fixing the boundary under which each arc meets the co-core at most twice. Remove tangencies locally. Cutting splits each arc into at most three arcs, so the cut at most triples the number of arcs, and later homeomorphisms fix all earlier cut boundaries.

The round must stop. Otherwise, after the last cut, slide the crossings of each co-core to the positions of distinct chords in order on its two copies, respecting any twist. Every cut has fewer crossings than the capacity of its band, so at least one chord position remains unused on each cut. Reconnecting at the assigned positions therefore gives a disk drawing omitting a chord, contrary to Lemma~\ref{lem:rigid}.

\subhead{Returning to the straight drawing}
If this round takes $d$ cuts, the last cut meets at most $3^{d-1}L$ arcs, each at most twice. Its band therefore has capacity $m\le 2\cdot 3^{d-1}L\le 3^dL$. Switch to the straight drawing on the remaining surface.

In the first round $L=K$. All bands now free have capacity at most $m$: earlier cuts have no larger capacity because the strips are cut in nondecreasing order, and every band never given a strip is no larger than a selected band. Since $p\le K$ and $m\le 3^d K$, the new arc count is at most $p+rm\le K+r\cdot 3^d K\le (r+1)3^d K$.

Each later round starts with the straight drawing. The arcs from previously freed bands are already counted in $L$. Only the $d$ newly freed bands add arcs. Each adds at most $m$, so the new count is at most
\[
L+d m\le (1+d3^d)L\le 6^d L.
\]
The last inequality follows from $1+d3^d\le(1+d)3^d\le2^d3^d=6^d$, using $1+d\le2^d$.
The rounds cut $s$ strips in total. The final straight drawing has $h$ arcs by \eqref{eq:count}. Multiplying the first-round factor $(r+1)3^{d_1}\le (r+1)6^{d_1}$ with the later-round factors $6^{d_i}$ ($\sum d_i=s$) gives $h\le (r+1)6^s K$.
\end{proof}

\par\smallskip\noindent\emph{\textbf{Proof of the upper bound in Theorem~\ref{th:main}.}}\quad
Apply Lemma~\ref{lem:cut} to the drawing of Section~\ref{sec:large}. Since $r\le3(k+1)^{ak}+4k$ by \eqref{eq:nbands} and $p\le k$, we have $\log(r+1)=O(k\log(k+1))$ and $\log(p+k^2)=O(\log(k+1))$. Therefore
\[
h\le(r+1)6^{24k^2}(p+k^2)=2^{O(k^2)}.
\]
For sufficiently large absolute $C_0$, taking $h=\lceil2^{C_0 k^2}\rceil$ forces $\bag(G)\le(k+1)^{ak}(4h^2)^b=2^{O(k^2)}$. This proves the upper bound in Theorem~\ref{th:main}.\hfill$\square$

\section{The Unique Linkage Theorem and nonplanarity}\label{sec:consequences}

\subsection{Proof of the Unique Linkage Theorem and consequences}\label{sec:spanning}
\noindent\emph{\textbf{Proof of Theorem~\ref{th:unique}.}}\quad
The lower bound $\ell_{\mathrm{u}}(k)\ge 2^{ck^2}$, with the same constant $c>0$ as in Theorem~\ref{th:main}, follows immediately from $\ell(k)\le\ell_{\mathrm{u}}(k)$ and the $1$-planar construction of Section~\ref{sec:finishlower} (which has maximum degree three and all terminals of degree one).

For the upper bound, let $G$ admit a linkage for at most $k$ demands such that every linkage for those demands spans $V(G)$ (the setting of \citet[Theorem~1]{conference:kawarabayashi:STOC:10}), and fix one such linkage $F$. If there are no demands, the spanning linkage is empty and $G$ has no vertices. If there is one demand, $F$ is a spanning path; since $G$ is simple, any edge outside $F$ creates a shortcut omitting a vertex. Thus $G=F$ and $\tw(G)\le1$. Assume there are at least two demands, so $k\ge 2$. We use conflicts to make $F$ the unique admissible linkage in a bounded-degree spanning subgraph.

By \citet{conference:chekuri:SODA:15}, $G$ has a subgraph $H$ of maximum degree at most three with $\bag(G)\le(\bag(H)+1)^{O(1)}$ (take the subdivision of their topological minor). In the simple spanning subgraph $F\cup H$, declare two distinct jumps to be in \emph{conflict} if a link of $F$ joins an endpoint of one to an endpoint of the other. Every jump lies in $E(H)\setminus E(F)$. Each of its ends meets at most two links of $F$. The other end of each such link meets at most three edges of $H$ (none if it is outside $H$), and hence at most three jumps in $F\cup H$. Thus each jump conflicts with at most $2\cdot 2\cdot 3=12$ other jumps. By the handshaking lemma, the number of conflicting pairs among any $m$ jumps is at most $12m/2=6m$. Thus the conflict condition in the Grid Lemma holds with $\lambda=6$.

Every linkage $F'$ in $F\cup H$ for the same demands is also a linkage in $G$ and therefore spans $V(G)=V(F\cup H)$. Since $F'$ and $F$ span the same vertex set and have the same terminals, $\deg_{F'}(v)=\deg_F(v)=1$ at each terminal and $\deg_{F'}(v)=\deg_F(v)=2$ at every other vertex. Equality of degrees gives $|E(F')|=|E(F)|$. Thus, if $F'\ne F$, the edge set $E(F')$ cannot contain all of $E(F)$; in particular, $F'$ omits a link $xy$ of $F$. Consequently $F'$ must contain a jump incident with $x$ and a jump incident with $y$. These two jumps are distinct because $G$ is simple and $xy$ is a link rather than a jump; they conflict via $xy$, so $F'$ is not admissible.

Apply Lemma~\ref{lem:grid}\textup{(i)} to $F\cup H$ with $\lambda=6$ and $h=\ell(k)+2$ (finite by Theorem~\ref{th:main} and monotonicity of $\ell$; also $h\ge2$). If $\bag(F\cup H)>(k+7)^{ak}(\ell(k)+2)^b$, then keeping $F$ together with the $h(h-1)$ conflict-free jumps from Lemma~\ref{lem:grid}\textup{(i)} yields a graph $G^*$ in which every linkage for the demands is admissible in $F\cup H$ and therefore equals $F$. Thus $F$ is vital in $G^*$, so $\tw(G^*)\le\ell(k)$ by the definition of $\ell(k)$. On the other hand, contracting the intervals $I_{i,j}$ gives an $h\times h$ grid minor in $G^*$, implying $\tw(G^*)\ge h-1=\ell(k)+1$, a contradiction. By Theorem~\ref{th:main}, $\ell(k)=2^{O(k^2)}$. Since $a,b$ are absolute constants and $(k+7)^{ak}=2^{O(k\log(k+1))}$,
\[
  \bag(H)\le\bag(F\cup H)\le (k+7)^{ak}(\ell(k)+2)^b = 2^{O(k^2)},
\]
and therefore $\tw(G)<\bag(G)\le(\bag(H)+1)^{O(1)}\le 2^{O(k^2)}$. This establishes $\ell_{\mathrm{u}}(k)\le 2^{O(k^2)}$ and completes the proof of Theorem~\ref{th:unique}.\hfill$\square$

We conclude this subsection with two direct consequences of Theorem~\ref{th:unique}. For demands $(s_i,t_i)$ with distinct terminals, an \emph{edge-disjoint solution} is a set of pairwise edge-disjoint paths, one joining $s_i$ to $t_i$ for each demand. Define
\[
\begin{aligned}
\ell_{\mathrm{e}}(k)=\max\{\,\tw(G):{}&G\text{ admits an edge-disjoint solution for at most }k\text{ demands, and}\\
 &\text{every edge-disjoint solution for those demands spans }V(G)\,\}.
\end{aligned}
\]

\begin{corollary}[Edge-disjoint paths]\label{cor:edge-disjoint}
We have $\ell_{\mathrm{e}}(k)=2^{\Theta(k^2)}$. The same bound holds if uniqueness of the edge-disjoint solution is also required, and the lower bound is achieved by the $1$-planar graphs of Section~\ref{sec:finishlower}.
\end{corollary}
\begin{proof}
For the lower bound, the $1$-planar construction of Section~\ref{sec:finishlower} has maximum degree three, all terminals of degree one, and a vital linkage $F$ of at most $k$ paths with treewidth at least $2^{ck^2}$ (for the constant $c>0$ from Theorem~\ref{th:main} and all sufficiently large $k$). In any edge-disjoint solution, two paths sharing a nonterminal would require at least $2+2=4$ incident edges. If they shared a terminal, the path ending there and the other path would require at least $1+2=3$ incident edges. Both cases contradict the degree bounds. Thus every edge-disjoint solution is vertex-disjoint, coincides with $F$, and spans the graph, giving $\ell_{\mathrm{e}}(k)\ge 2^{ck^2}$.

For the upper bound, let $G$ admit an edge-disjoint solution for at most $k$ demands such that every edge-disjoint solution for those demands spans $V(G)$, and choose one, say $F$, with the fewest edges. Construct a graph $D$ by making the paths of $F$ pairwise vertex-disjoint (including their terminals), joining all copies of each vertex of $G$ into a clique, and adding, for each edge $xy\in E(G)\setminus E(F)$, one edge between an arbitrary copy of $x$ and an arbitrary copy of $y$. Because $G$ is simple and the paths of $F$ are simple and edge-disjoint (each vertex appearing at least once), $D$ is simple and contracting the cliques recovers $G$. In particular, $\tw(G)\le\tw(D)$.

The copied paths form a spanning linkage in $D$ for at most $k$ demands with distinct terminals. Suppose $D$ had a linkage $L$ for these copied demands omitting at least one vertex. Write $F=\{P_1,\ldots,P_p\}$, where $p\le k$. The paths are copied disjointly and are edge-disjoint in $G$, so $|V(D)|=\sum_{i=1}^{p}(|E(P_i)|+1)=|E(F)|+p$. Hence $|E(L)|=|V(L)|-p<|V(D)|-p=|E(F)|$. Contracting the cliques maps $L$ to pairwise edge-disjoint walks between the original demands in $G$ (each edge of $E(G)$ appears exactly once in $D$ outside the cliques), using at most $|E(L)|<|E(F)|$ edges in total. Erasing cycles from these walks produces an edge-disjoint solution in $G$ with strictly fewer edges than $F$, a contradiction. Therefore every linkage for the copied demands spans $D$, and Theorem~\ref{th:unique} yields $\tw(G)\le\tw(D)\le\ell_{\mathrm{u}}(k)$. Taking the maximum over $G$ gives $\ell_{\mathrm{e}}(k)\le\ell_{\mathrm{u}}(k)\le2^{O(k^2)}$.
\end{proof}

\begin{corollary}[Unit edge lengths]\label{cor:unit-lengths}
Let $G$ be a finite simple graph. In either the vertex-disjoint or edge-disjoint setting, let $F$ be a solution in $G$ for at most $k$ demands (with distinct terminals) that uses the fewest edges. Then $\tw(G[V(F)])\le 2^{O(k^2)}$.
\end{corollary}
\begin{proof}
Note that $G[V(F)]$ retains all unused edges between visited vertices. For vertex-disjoint paths, any linkage $F'$ in $G[V(F)]$ omitting a vertex has fewer edges than $F$, because $|E(F')|=|V(F')|-p<|V(F)|-p=|E(F)|$ where $p\le k$ is the number of demands. Thus every linkage in $G[V(F)]$ spans $V(F)$, and Theorem~\ref{th:unique} yields $\tw(G[V(F)])\le\ell_{\mathrm{u}}(k)\le 2^{O(k^2)}$.

For edge-disjoint paths, $F$ still uses the fewest edges among solutions in $G[V(F)]$, since each is also a solution in $G$. Applying the construction from the proof of Corollary~\ref{cor:edge-disjoint} to $G[V(F)]$ and $F$ therefore produces a simple graph $D$ contracting to $G[V(F)]$ in which every linkage for the copied demands spans $D$. Hence $\tw(G[V(F)])\le\tw(D)\le\ell_{\mathrm{u}}(k)\le 2^{O(k^2)}$.
\end{proof}

\subsection{Interpolation with nonplanarity}\label{sec:nonplanar}
The planar bound $2^{\Theta(k)}$ and the general bound $2^{\Theta(k^2)}$ suggest measuring how the maximum treewidth grows with the distance to planarity. For vertex-disjoint paths, let $b\ge 0$ bound the crossing number or the minimum number of vertices or edges whose deletion leaves a planar graph.

\begin{corollary}\label{cor:nonplanar}
For each of these three parameters, for all sufficiently large $k$ and all $b\ge0$, the maximum treewidth of a graph with a vital linkage of at most $k$ paths is $2^{\Theta(\min\{k^2,k+b\})}$, with constants independent of $k$ and $b$. The same bound holds in the setting of Theorem~\ref{th:unique}.
\end{corollary}
\begin{proof}
\subhead{Lower bound}
Assume $k\ge 36$. For $b\le\max\{k,120\}$, the planar examples of \citet{journal:adler:JCTB:19} have parameter value $0\le b$, admit vital linkages of $k$ paths (so every linkage spans), and have treewidth at least $2^k-1$. Since $k+b\le 2k+120\le \frac{16}{3}k$, this yields $2^{\Omega(\min\{k^2,k+b\})}$.

For $b>\max\{k,120\}$, we have $k/18\ge2$ and $\sqrt{b/15}>2$. Thus $n=\lfloor\min\{k/18,\sqrt{b/15}\}\rfloor$ satisfies $n\ge2$. For example, $k=36$ and $b=121$ give $n=2$ and $15n^2=60\le b$. The construction uses $18n-4<k$ demands and has a vital linkage in a drawing with $15n^2$ crossings. Deleting one edge or one of its ends at each crossing yields a planar graph after at most $15n^2\le b$ deletions. Thus all three parameters are at most $b$. Since $n\ge 2$, we have $\lfloor 3n^2/2\rfloor\ge n^2+2$, giving treewidth at least $h-1\ge 2^{n^2}$. Since $n\ge\frac12\min\{k/18,\sqrt{b/15}\}$, we have $n^2\ge\frac14\min\{k^2/324,b/15\}=\Omega(\min\{k^2,b\})$. Here $k<b$ gives $b>(k+b)/2$, so $n^2=\Omega(\min\{k^2,k+b\})$, proving the lower bound.

\subhead{Upper bound} Since edge deletions and crossings reduce to vertex deletion by deleting one endpoint of each deleted edge or one endpoint of a crossing edge at each crossing, it suffices to prove the upper bound for vertex deletion. 

By Theorem~\ref{th:unique}, we already have $\tw(G)\le2^{O(k^2)}$. It therefore suffices to prove $\tw(G)\le2^{O(k+b)}$, since the two bounds together give $\tw(G)\le2^{O(\min\{k^2,k+b\})}$. Suppose $G-X$ is planar with $|X|\le b$, and fix a linkage $F$ of at most $k$ paths in $G$ such that every linkage for its demands spans $V(G)$. Deleting one vertex from a collection of paths increases its number of components by at most one. Hence $F-X$ has at most $k+|X|\le k+b$ path components. Let $S$ collect the vertices in singleton components. Since $F-X$ has at most $k+b$ components, $|S|\le k+b$ and hence $|X\cup S|\le b+(k+b)=k+2b$. Put $G'=G-(X\cup S)$. Prescribe the endpoints of each remaining component of $F-X$ as a demand in $G'$ (at most $k+b$ demands in total, all with distinct terminals). Any linkage in $G'$ for these demands extends to one in $G$ for the original demands by restoring $X$, $S$, and the links of $F$ incident with $X$ (including those incident with $S$). The extended linkage spans $G$, so the linkage in $G'$ spans $V(G')$.

Each connected component of $G'$ contains at least one demand and likewise has every linkage spanning its vertex set. For a planar graph with a linkage for at most $k+b$ demands, \citet[Theorem~1]{journal:adler:JCTB:17} show that treewidth above a threshold of $O((k+b)^{3/2}2^{k+b})$ guarantees a linkage for those demands that avoids some vertex. Since every linkage in each component spans it, each component has treewidth $2^{O(k+b)}$; hence $\tw(G')\le2^{O(k+b)}$. Adding $X\cup S$ to every bag of a tree decomposition of $G'$ gives $\tw(G)\le\tw(G')+|X\cup S|\le 2^{O(k+b)}$. 
\end{proof}

\section*{Acknowledgement}
OpenAI's ChatGPT (GPT-6.2 and GPT-6.3) was used for research exploration, proof checking, and manuscript preparation.
The authors independently verified the results, reorganized the paper's structure, rewrote the manuscript, and take full responsibility for its content.

\bibliographystyle{apalike}
\bibliography{VLT}

\appendix
\phantomsection
\addcontentsline{toc}{section}{Proof of the Grid Lemma}
\section*{Proof of the Grid Lemma}
Assume the hypotheses of Lemma~\ref{lem:grid} on page~\pageref{lem:grid}. We pass from $G$ to $R$ and then to $J$, retaining every link of $F$ and controlling the loss in width at each step. Appendices~\ref{sec:orders} and~\ref{sec:rails} provide the width comparisons; we then use a drawing of $J$ in Appendix~\ref{sec:gridproof} to construct the surface and rows for \textup{(ii)}, followed by the columns for \textup{(i)}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1pt,y=-1pt,>=Stealth,font=\small,
routebox/.style={rectangle,rounded corners=3pt,draw=bccBlue!65,fill=bccBlue!4,minimum height=48pt,text width=113pt,inner sep=4pt,align=center},
arrow/.style={->,semithick,bccInk}]
\node[routebox] (a) at (0,0) {\stage{sec:orders}{\textbf{A}\quad $G\longrightarrow R$}\\Monotone matchings\\and balanced prefixes};
\node[routebox,draw=bccTeal!80!black!70,fill=bccTeal!5] (b) at (153,0) {\stage{sec:rails}{\textbf{B}\quad $R\longrightarrow J$}\\Remove branches\\one piece at a time};
\node[routebox] (c) at (306,0) {\stage{sec:gridproof}{\textbf{C}\quad $J\longrightarrow$ grid}\\Rows across rectangles\\Columns along strips};
\draw[arrow] (a)--(b);
\draw[arrow] (b)--(c);
\end{tikzpicture}
\caption{The two width comparisons are \eqref{eq:sparse} and Lemma~\ref{lem:compare}. The embedding of $J$ gives both the grid and the order of its rows.}
\label{fig:gridmap}
\end{figure}
\section{Ordering the jumps}\label{sec:orders}
A jump joins distinct paths of $F$, since a shortcut would be admissible. Throughout the appendix $A$ denotes a bound of the form $(k+\lambda+1)^{O(k)}$ whose absolute constant may increase. Set $b_0=100k$ and $B=\lambda b_0^2+2$.

\subhead{Selecting jumps}
From $m$ disjoint groups of $\lambda m+1$ jumps each we can choose one per group without conflicts. Indeed, put $u=\lambda m+1$. The $m$ groups contain $mu$ jumps in total, so the conflict condition bounds their number of conflicting pairs by $\lambda(mu)$. Independent uniform choices select each conflict between different groups with probability $1/u^2$, and no conflict within a group. Thus they select at most $\lambda mu/u^2=\lambda m/(\lambda m+1)<1$ of them in expectation. The number selected is a nonnegative integer, so some choice selects none. In particular $B=\lambda b_0^2+2>\lambda m+1$ choices per group suffice when $m\le b_0^2$.

\subhead{Hitting intervals}
By \citet[Theorem~1]{journal:alon:DCG:98}, a finite family of unions of at most $d$ closed intervals on a line with at most $\nu$ pairwise disjoint members can be hit by $2d^2\nu$ points. Concatenate the paths, using integer positions. Rounding up keeps each hit in its interval.

We use these tools and restrictions on the order of jumps to retain monotone matchings in a subgraph $R$.

\subsection{Monotone matchings of jumps}\label{sec:lists}
Number four conflict-free jumps by their distinct ends along one path. Their other ends cannot occur in order $2143$ on a second path. The exchange in Figure~\ref{fig:swap} restores the pairs, violating uniqueness. Reversing the second path also forbids $3412$.

\begin{figure}[ht]
\centering

\begin{tikzpicture}[x=1cm,y=1cm,font=\small, line cap=round]
  \draw[bccGray,densely dashed] (0,0)--(7.5,0) (0,1.3)--(7.5,1.3);
  \draw[ink,very thick] (-.8,1.3)--(0,1.3)--(2.5,0)--(5,0)--(7.5,1.3)--(8.3,1.3);
  \draw[accent,very thick] (-.8,0)--(0,0)--(2.5,1.3)--(5,1.3)--(7.5,0)--(8.3,0);
  \foreach \i [evaluate=\i as \x using 2.5*(\i-1)] in {1,2,3,4}{
    \fill[ink] (\x,1.3) circle(2pt) node[above=2pt] {$a_{\i}$};
    \fill[ink] (\x,0) circle(2pt) node[below=2pt] {$b_{\i}$};
  }
\end{tikzpicture}
\caption{The exchange for $2143$. The two colors trace the replacement paths. Two diagonal edges that cross in the drawing have no common vertex.}
\label{fig:swap}
\end{figure}

On two fixed paths, consider two groups of $B$ jumps each such that on each path all ends of one group precede all ends of the other. The groups are \emph{increasing} if the group orders agree, \emph{decreasing} otherwise. Call an interval on each path a \emph{mixed pair} if both patterns occur between them.

Two disjoint mixed pairs in the same order give $2143$ by choosing decreasing groups in both. In opposite orders, increasing groups give $3412$. Each choice uses one jump from each of four groups of size $B$. Since $B=\lambda b_0^2+2\ge4\lambda+1$, the selection argument gives four conflict-free jumps. Thus $2d^2\nu=8$ marks hit all mixed pairs by the interval theorem ($d=2$, $\nu=1$).

\subhead{Taking prefixes}
For this path pair split at the marks, omitting them. Direct each resulting pair $P,Q$ to exclude decreasing groups, reversing $Q$ if necessary.

At step $i$ take the shortest prefixes $P_i,Q_i$ each containing ends of at least $B$ remaining jumps. Some jump joins $P_i$ to $Q_i$. Otherwise, $B$ jumps go from $P_i$ to the suffix of $Q$, and $B$ go from $Q_i$ to the suffix of $P$; these give decreasing groups. Keep one joining jump. Remove both prefixes and all jumps meeting them. With fewer than $B$ jumps left, take both remainders and keep one jump if any.

After step $i$, all later kept jumps have their ends beyond $P_i$ on $P$ and beyond $Q_i$ on $Q$. Thus the kept jumps have distinct ends in the same order on both paths and form a \emph{monotone matching}. For each of the $\binom{k}{2}$ path pairs, the marks leave at most $9$ intervals on either path and hence at most $9^2$ interval pairs. Thus there are $O(k^2)$ interval pairs in total; let $R$ consist of $F$ and the resulting matchings.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.96cm,y=.73cm,font=\small,line cap=round,>=Stealth]
\fill[bccBlue!6,rounded corners=2pt](4.18,-.22)rectangle(8.36,2.18);
\foreach \x in {4.18,8.36}\draw[bccGray,dashed,thick] (\x,-.60)--(\x,2.6);
\draw[ink,thick,->](0,2)node[left]{$P$}--(12.75,2);
\draw[ink,thick,->](0,0)node[left]{$Q$}--(12.75,0);
\foreach \x/\n in {2/1,6.27/2,10.37/3}{
\node[above] at (\x,2.04){$P_\n$};
\node[below] at (\x,-.04){$Q_\n$};}
\draw[bccTeal!90!black,line width=2.1pt] (1,0)--(2.42,0)--(2.42,2)--(11.5,2);
\foreach \x/\y in {3.34/2.42,7.38/7.38}{
 \draw[bccGray,very thick] (\x,2)--(\y,0);
 \fill[ink] (\x,2) circle(1.75pt) (\y,0) circle(1.75pt);
}
\foreach \x in {2.42,5.23,12.14}{
 \draw[bccBlue,very thick] (\x,2)--(\x,0);
 \fill[bccBlue] (\x,2) circle(2pt) (\x,0) circle(2pt);
}
\draw[bccRed,densely dashed,thick](1,0)--(11.5,2);
\fill[bccRed](1,0) circle (2pt)node[below]{$y$} (11.5,2) circle (2pt)node[above]{$x$};
\fill[ink] (9.24,2) circle(2pt)node[above]{$v$};
\end{tikzpicture}
\caption{For $B=2$ keep the blue jumps. The green route restores $xy$ from step 1. A second jump from $Q_1$ to $P_3$ would give decreasing groups with the two jumps in the shaded block.}
\label{fig:frontier}
\end{figure}

\subhead{Restoring jumps}
For a jump $xy$ removed at step $j$, with $x\in P$ and $y\in Q$, route from $x$ to $y$ along $P,Q$ via the jump kept at that step. At least one end of $xy$ lies in $P_j$ or $Q_j$. Add an end of $xy$ in $P_j$ or $Q_j$ to every original bag meeting the route. These bags form a subtree containing all bags of both ends. We use this rule again in Section~\ref{sec:thin}.

At $v\in P_i$, steps $i$ and $i-1$ add at most $4B$ vertices (at most $B$ from each of $P_i,Q_i,P_{i-1},Q_{i-1}$). By minimality each of their four prefixes contains at most $B$ distinct remaining ends. Later routes miss $v$. An earlier route from step $j<i-1$ reaching $v$ has $x\ge v$ and $y\in Q_j$. Fewer than $B$ jumps do this, or they form decreasing groups with $B$ jumps meeting $P_{i-1}$ at step $i-1$ (Figure~\ref{fig:frontier}). The same holds on $Q$. Thus each $v$ receives at most $4B+B=5B$ added vertices per interval pair: at most $4B$ from steps $i,i-1$ and fewer than $B$ from earlier steps. Summing over the $O(k^2)$ interval pairs adds at most $O(k^2B)$ vertices per original bag vertex. Adding the $O(k^2)$ marks to every bag therefore gives
\begin{equation}\label{eq:sparse}
                  \bag(G)\le\bigl(1+O(k^2B)\bigr)\bag(R)+O(k^2)\le A\bigl(1+\bag(R)\bigr).
\end{equation}

\subsection{Ordering copies of a window}\label{sec:window}
Monotonicity orders each matching alone; to align matchings around cycles we track repeated patterns. A \emph{window} on a connected graph $H$ assigns its vertices disjoint nonempty intervals of $F$ and each edge one or more jumps of one monotone matching between the corresponding intervals. Intervals may lie on the same path.

We record the labeled graph, the path and order of its intervals and the matching of each edge. For $|V(H)|\le b_0$ and $|E(H)|<2b_0$ there are $(b_0 k^2)^{O(b_0)}\le A$ records, and windows with the same record are \emph{copies}.

\subhead{How order propagates}
Consider copies with disjoint interval unions, and sort their intervals along the common path at one vertex of $H$. Monotonicity gives this order or its reverse at each neighbor, hence everywhere by connectedness. With at least two copies, directing the intervals in copy order gives \emph{consistent directions}, meaning that every edge matching is increasing in the chosen directions.

\subhead{Cycles}
On an oriented simple cycle of length $d\le b_0$ give each step $B$ choices. Call its vertices \emph{positions}. At each position the preceding step gives the incoming ends and the next step the outgoing ends.

\begin{lemma}\label{lem:cycles}
There is a set $X$ of at most $A$ vertices containing the marks from Section~\ref{sec:lists} such that every such window avoiding $X$ admits consistent directions. In any consistent directions, some incoming end precedes or equals an outgoing end at the same position.
\end{lemma}
\begin{proof}
We bound a packing of counterexamples with disjoint interval unions. Suppose one record occurs $2d^{2d}$ times; by order propagation, these copies admit consistent directions. Each edge has $B\ge2$ jumps in one monotone matching, so it fixes the relative directions of its ends. Since the cycle is connected, only two choices remain, related by global reversal.

In each counterexample some choice puts all outgoing ends strictly before all incoming ends at every position. There are only two choices, so among the $2d^{2d}$ copies we can keep $d^{2d}$ sharing one choice. Sort these copies at one position in its chosen direction. Every position now advances in copy order.

\subhead{Separating the spans}
Several positions may lie on one path. Group consecutive positions on each path that point the same way. In one copy, the \emph{span} of a group runs from its first interval to its last. On each path, every interval of one group precedes every interval of the next group, even when they belong to different copies. This remains true when we restrict the list of copies. Indeed, at each change of direction the two closest intervals occur together in the first or last copy: the first when the groups point away from each other, the last when they point towards each other.

We want the same $d$ copies to have disjoint spans within \emph{every} group. Divide the current list into $d^2$ equal consecutive blocks numbered from $0$. Within a group, number its $r$ positions in its direction. Write $I_i(t)$ for the interval at position $i$ in the first copy of block $t$, and $<$ for strict precedence along the path in this direction.

If $I_i(t+1)<I_{i+1}(t)$ for some $1\le i<r$ and $0\le t<d^2-1$, keep just block $t$. By monotonicity every interval at $i$ in this block precedes every interval at $i+1$ in it. Split the group there and repeat. Each split increases the number of groups by one. Since the $d$ positions give at most $d$ groups, there are at most $d-1$ splits. Each split divides the list size by $d^2$, so at least $d^{2d}/(d^2)^{d-1}=d^2$ copies remain.

Otherwise all these comparisons reverse, since the intervals are disjoint. For $r\ge2$ and $t+d<d^2$ we get
\[
 I_r(t)<I_{r-1}(t+1)<\cdots<I_1(t+r-1)<I_1(t+d).
\]
The last inequality uses $r\le d$. In particular, for $0\le j<d-1$, it gives $I_r(jd)<I_1((j+1)d)$. For a singleton the order is automatic. Thus the first copies of blocks $0,d,\ldots,(d-1)d$ have disjoint spans in every group.

\subhead{A cycle of groups}
From the first position of each group follow one step of the original cycle and draw an arrow to the group reached. Each arrow changes paths and therefore cannot return to the same group. Since every group has an outgoing arrow, following arrows eventually gives a directed cycle of $e$ groups, with $2\le e\le d$. In each of them the outgoing ends precede the incoming ends, since we leave from its first position.

Take $e$ of the chosen copies in order. The $e^2$ sets of $B$ jumps are disjoint, since different arrows use distinct edges of the original simple cycle and different copies have disjoint intervals. As $e\le b_0$, we have $B=\lambda b_0^2+2\ge\lambda e^2+1$. The selection argument therefore gives one jump per set without conflicts.

\begin{figure}[ht]
\centering

\begin{tikzpicture}[x=1cm,y=.77cm,font=\small,line cap=round,line join=round]
  \foreach \j in {0,1,2}{
    \draw[bccGray, densely dotted] (0,\j)--(10,\j);
  }
  \foreach \x/\n in {2/1,5/2,8/3}{
    \node[font=\footnotesize,text=bccGray!80!black] at (\x,2.52) {copy \n};
  }
  \draw[ink,very thick] (0,2)--(1,2)--(3,1)--(4,1)--(6,0)--(7,0)--(9,2)--(10,2);
  \draw[accent,very thick] (0,1)--(1,1)--(3,0)--(4,0)--(6,2)--(7,2)--(9,1)--(10,1);
  \draw[bccTeal!85!black,very thick] (0,0)--(1,0)--(3,2)--(4,2)--(6,1)--(7,1)--(9,0)--(10,0);
  \foreach \y/\j in {2/1,1/2,0/3}{
    \node[left] at (0,\y) {$u_{\j}$};
    \node[right] at (10,\y) {$v_{\j}$};
    \foreach \x in {1,3,4,6,7,9} \fill[ink] (\x,\y) circle(1.6pt);
  }
\end{tikzpicture}
\caption{Three copies shift the exits three times, restoring every $u_i$--$v_i$ pair. Dotted sections are omitted. Crossings are not vertices.}
\label{fig:cycles}
\end{figure}

On each group the chosen ends occur in order $o_1<i_1<\cdots<o_e<i_e$, with $o_j$ outgoing and $i_j$ incoming. Delete the edges and internal vertices from $o_j$ to $i_j$ and insert the chosen jumps. In each copy the paths advance one group around the cycle, so after $e$ copies every entry reaches its original exit. For example, Figure~\ref{fig:cycles} has $e=3$: three successive advances take a path through the other two groups and back to its starting group. The group spans are disjoint, so we can keep $F$ elsewhere. This contradicts uniqueness.

Thus each record contributes fewer than $2d^{2d}\le 2b_0^{2b_0}$ copies. There are at most $A$ records, so the packing has size at most $2b_0^{2b_0}A$. Each window has at most $b_0$ intervals; the interval theorem therefore gives a hitting set of size at most $2b_0^2\cdot 2b_0^{2b_0}A$, which is at most $A$ after increasing its constant. Add the initial marks to obtain $X$.
\end{proof}

\subsection{Sweeps and separators from balanced prefixes}\label{sec:sweep}
We use the set $X$ from Lemma~\ref{lem:cycles} to construct sweeps on portions of the paths. Call the maximal intervals of $F-X$ \emph{tracks}. The span of a set on a track is the smallest interval of the track containing its vertices there. The jumps of $R$ between two tracks form their \emph{track matching}. It is a consecutive part of one matching of Section~\ref{sec:lists}, possibly empty, since the tracks avoid all initial marks. A \emph{sweep} interleaves the chosen tracks, respecting a direction on each. Its width is the maximum number of edges of $R$ crossing a prefix cut within the chosen tracks.

\begin{lemma}\label{lem:sweep}
Any $b_0$ or fewer tracks admit a sweep of width at most $c_0=b_0+b_0^2 B$. For any $Y\subseteq V(F)\setminus X$ of size at most $A$, there is a set $Z\supseteq X\cup Y$ of size at most $A$ such that every connected set in $R-Z$ on at most $b_0$ tracks spans an interval avoiding $Y$ on each track it meets.
\end{lemma}
\begin{proof}
Fix at most $b_0$ tracks. Call a track matching \emph{large} if it has more than $B$ jumps. Direct the tracks consistently along a spanning forest of the pairs with large matchings. An inconsistent pair would close a cycle with no consistent directions, contrary to Lemma~\ref{lem:cycles} applied to $B$ jumps per edge.

\subhead{One rule for both conclusions}
Take a prefix on each track. Call the prefixes \emph{balanced} if at most $B$ jumps of each track matching cross from their union to its complement. Only large matchings impose a restriction. In each of these, all crossing jumps go from the same track's prefix to the other track's suffix, by monotonicity.

Draw $P\to Q$ if a large matching has $B$ jumps from the prefix of $P$ to the suffix of $Q$. A directed cycle would put all outgoing ends inside and all incoming ends outside each prefix. Lemma~\ref{lem:cycles} forbids this, so the arrows are acyclic.

\subhead{Building the sweep}
Start with empty prefixes. Advance a sink among unfinished tracks by one vertex. It cannot point to a finished track, since a finished track has an empty suffix. In each matching at most one jump changes status, so balance persists. With at most $B$ crossing jumps per pair and one crossing link per track, the width is at most $b_0+b_0^2B=c_0$.

\subhead{Finding a cut at a prescribed vertex}
For $v\in Y$ on the chosen tracks take balanced prefixes containing $v$ of minimum total size. Full tracks are feasible. If a prefix on $Q$ ends at $u\ne v$, deleting $u$ must create $B+1$ crossings in some matching. These $B+1$ jumps run from a prefix on some $P$ to the enlarged suffix on $Q$, since the new crossing uses $u$. Deleting $u$ changes at most one jump in this matching, so exactly $B$ of them crossed before the deletion. Hence $P\to Q$. By monotonicity these $B+1$ jumps use the last $B+1$ included ends on $P$ in this matching. One has mate $u$ (Figure~\ref{fig:order}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.36cm,y=1cm,font=\small,>=Stealth,line cap=round]
 \fill[bccBlue!7,rounded corners=2pt] (.5,1.22)--(5.48,1.22)--(5.48,.81)--(3.48,.19)--(3.48,-.22)--(.5,-.22)--cycle;
 \foreach \y/\id in {1/P,0/Q}{
   \draw[ink,->] (.35,\y)--(7.66,\y);
   \node[left] at (.35,\y) {$\id$};
 }
 \foreach \i in {1,...,7}{
   \ifnum\i<4 \def\tone{bccGray}\else\ifnum\i<6 \def\tone{bccRed}\else\def\tone{bccGray}\fi\fi
   \draw[\tone,line width=.92pt] (\i,1)--(\i,0);
 }
 \foreach \i in {1,...,7}{
   \ifnum\i<6 \fill[bccBlue] (\i,1) circle(2.25pt);\else\draw[fill=white] (\i,1) circle(2.15pt);\fi
   \ifnum\i<4 \fill[bccBlue] (\i,0) circle(2.25pt);\else\draw[fill=white] (\i,0) circle(2.15pt);\fi
   \node[above=1.3pt] at (\i,1) {$x_{\i}$};
   \node[below=1.3pt] at (\i,0) {$y_{\i}$};
 }
 \node[anchor=west] at (7.75,1) {5 ends};
 \node[anchor=west] at (7.75,0) {3 ends};
 \draw[bccTeal!85!black,line width=1.1pt,->] (9.42,1.14)--(9.42,-.14);
 \node[right,bccTeal!85!black] at (9.60,.5) {$P\to Q$};
\end{tikzpicture}
\caption{For $B=2$, the shaded prefixes are balanced. The two red jumps give $P\to Q$. If we remove $y_3$, the crossing jumps have ends $x_3,x_4,x_5$ on $P$. Marking these three ends and their mates finds $y_3$.}
\label{fig:order}
\end{figure}

Follow these arrows backwards from any nonempty prefix. Each predecessor is nonempty. Since there are at most $b_0$ tracks, by acyclicity we stop in fewer than $b_0$ steps, necessarily at a prefix ending at $v$. In particular the cut separates the vertices before $v$ from those after $v$ on its track.

\subhead{One separator for all track choices}
The minimum prefixes depend on the chosen tracks. We now mark vertices for all choices at once. Start with $M_0=Y$. In each of $b_0$ rounds retain all marks. From each mark, for every track matching on its track, take the nearest $B+1$ ends in each direction, including a coincident end, or all if fewer. Mark these ends and their mates. Write $M_i$ for the marks after round $i$. Since marks are retained, $Y=M_0\subseteq M_1\subseteq\cdots\subseteq M_{b_0}$. Put $Z=X\cup M_{b_0}$; in particular, $X\cup Y\subseteq Z$.

In the minimum prefixes above, a mark at the end of the prefix on $P$ finds $u$ in one round. Read each backward chain (of length at most $b_0-1$) in reverse, starting at $v\in M_0$; by induction, every nonempty prefix end lies in $M_{b_0-1}$, before the last round. In a large matching all crossing jumps use ends among the last $B$ included on the track whose prefix they leave. In a smaller matching there are at most $B$ ends on either track. Thus the last round covers every crossing jump. Each crossing link meets a marked prefix end. No connected set in $R-Z$ on these tracks can straddle $v$.

\subhead{Counting the marks}
For each matching of Section~\ref{sec:lists}, its nonempty restrictions to track pairs have disjoint spans on each side, by monotonicity. There are $O(k^2)$ such matchings, so each mark lies in at most $O(k^2)$ such spans. For any one track matching, marks outside its span on either side can select only its first or last $B+1$ jumps, however many such marks there are. There are fewer than $(k+|X|)^2$ track pairs. For each pair, marks outside its span can select only $O(B)$ jumps in total, independently of the number of such marks. Thus
\[
 |M_{i+1}|\le (1+O(k^2 B))|M_i|+O\bigl(B(k+|X|)^2\bigr).
\]
Only the first term scales $|M_i|$. Unrolling $b_0=100k$ rounds from $|M_0|=|Y|\le A$ with $B=\lambda b_0^2+2$ and $|X|\le A$ gives $|Z|\le |X|+|M_{b_0}|\le A$.
\end{proof}

\section{Removing branches}\label{sec:rails}
We locate the branches near the ends of a long path, so that each can be removed in a small piece attaching along a single track. To find the long path, we first hit windows in projections that violate this conclusion, then use Lemma~\ref{lem:sweep} to separate them.

\subsection{The shape of a projection}\label{sec:windows}
The \emph{projection} $\pi(D)$ of a connected set $D$ in $R-X$ identifies all vertices on the same track, even in separate intervals, and deletes loops and repeated edges. Call a vertex of a projection a \emph{branch vertex} if it has degree at least three. Recall $b_0=100k$.

\begin{lemma}\label{lem:stem}
There is a set $Z\supseteq X$ of size at most $A$ with the following property. If a connected set in $R-Z$ meets exactly $b_0$ tracks and its projection has a vertex of degree at least three, the projection contains a path of bridges with all internal vertices of degree two and at most $2k$ vertices outside it.
\end{lemma}
\begin{proof}
Call a projection on $b_0$ tracks violating if it has a branch vertex but no path as in the conclusion. We record a sparse spanning subgraph of each violating projection. This gives the same graph of token moves in every copy of a window.

\subhead{Preserving bridges}
In a violating projection $Q$, extend three edges at a branch vertex to a spanning tree $T$. For each $e\in E(T)$ that is not a bridge of $Q$, add one other edge of $Q$ joining the two components of $T-e$. Since $T$ has $b_0$ vertices and $b_0-1$ edges, the resulting graph $H$ satisfies $|V(H)|=b_0$ and $|E(H)|\le2b_0-2<2b_0$. Thus its size meets the conditions for the records in Section~\ref{sec:window}.

The edge added for $e$ closes a cycle through $e$, so every bridge of $H$ is a bridge of $Q$. Suppose $v$ has degree two in $H$ and both incident edges are bridges. If an edge $vw$ of $Q$ were omitted from $H$, then $vw$ together with a $v$--$w$ path in $H$ would form a cycle in $Q$. The first edge of that path is a bridge of $H$, but would lie on this cycle, contradicting that every bridge of $H$ is a bridge of $Q$. Thus $v$ still has degree two in $Q$. Hence a path as in the conclusion for $H$ would also work in $Q$.

By Lemma~4.9 of \citet{journal:bowler:JGT:23}, any $m\le 2k$ labeled tokens on $H$ can slide to any prescribed placement. Indeed, $b_0\ge m+2$ and the three chosen edges rule out a cycle graph, so failure would give just such a path with at most $m$ vertices outside it.

\subhead{Ordering the windows}
Consider windows on all such graphs $H$, using $b_0$ distinct tracks and one jump per edge. In any packing with disjoint interval unions there are at most $A$ records by Section~\ref{sec:window}. Fix one record and sort its copies at one vertex of $H$. At each vertex the intervals follow this order or its reverse along one path of $F$, changing tracks at most $|X|$ times. Split at each change. Within each of the at most $1+b_0|X|$ blocks the tracks are fixed and admit a common copy order.

\subhead{One plan for a block}
On each path of $F$ meeting the block, replace the portion from the start of its first selected track to the end of its last in path order. Its ends form a pair of ports. Read left and right in copy order (Figure~\ref{fig:ports}). Ports on the same side occupy distinct tracks, since the paths are disjoint and two ports on one track are at opposite ends.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.05cm,y=.58cm,font=\small,>=Stealth,line cap=round]
\foreach \x/\i in {1.8/1,4/2,8.4/{j-1},10.6/j}{
\fill[bccBlue!7,rounded corners=2pt] (\x-.51,-.29)rectangle(\x+.51,4.29);
\node[above]at(\x,4.29){$W_{\i}$};
}
\draw[bccGray,densely dashed,thick] (11.55,4)..controls (12.55,4)and(12.55,3)..(11.55,3)
 (.85,1)..controls(-.15,1)and(-.15,0)..(.85,0);
\foreach \y/\x/\z/\col in {4/.85/11.55/bccBlue,3/11.55/.85/bccBlue,2/.85/11.55/bccTeal!85!black,1/11.55/.85/bccRed,0/.85/11.55/bccRed}{
\draw[\col,thick](\x,\y)--(\z,\y);
\draw[->,\col,very thick]({.6*\x+.4*\z},\y)--({.4*\x+.6*\z},\y);}
\foreach \x/\y/\l/\col/\dir in {.85/4/a/bccBlue/left,.85/3/{a'}/bccBlue/left,.85/2/b/bccTeal!85!black/left,11.55/2/{b'}/bccTeal!85!black/right,11.55/1/c/bccRed/right,11.55/0/{c'}/bccRed/right}{
\fill[\col](\x,\y)circle(2.4pt);
\node[\dir] at (\x,\y){$\l$};}
\node[fill=white,inner sep=2pt] at (6.2,4.88){$\cdots$};
\end{tikzpicture}
\caption{Arrows follow $F$. Replace the tracks and dashed portions. Reconnect $a,a'$ from the left and $c,c'$ from the right. The through pair $b,b'$ uses one track across the middle.}
\label{fig:ports}
\end{figure}

Assign distinct tracks to the through pairs. Start a token at each left port. For each pair on the left, slide its tokens to adjacent tracks in $H$, join them and remove both. Slide the remaining tokens to their assigned tracks. Repeat from the right with the same assignments.

Choose a shortest plan on each side, so neither repeats a placement. Each of at most $2k$ tokens occupies one of $b_0$ tracks or is absent, giving at most $(b_0+1)^{2k}$ placements per side. The total number $t$ of slides and joins on both sides is therefore at most $2(b_0+1)^{2k}=2(100k+1)^{2k}=(k+1)^{O(k)}$.

\subhead{One jump per move}
Suppose the block has at least $t(\lambda t+1)+1$ windows. Reserve $\lambda t+1$ consecutive windows per move in plan order from each end, leaving at least one window in the middle for the through pairs.

Each reserved window supplies a jump for the required edge of $H$. The $t$ moves give $t$ disjoint groups of $\lambda t+1$ jumps. The selection argument of Appendix~\ref{sec:orders}, applied with $m=t$, therefore gives one jump per move without conflicts.

For a slide, follow the occupied track to the chosen jump, cross to the vacant track and continue there. For a join, connect the two approaching paths by the chosen jump. All other tokens continue straight, including through skipped windows. The windows are disjoint and occur in the same order on every track, so these moves preserve vertex-disjointness. Complete the through pairs on their assigned tracks across the middle and keep $F$ elsewhere. At most $2k$ tracks carry paths through the middle window. Since the window has $b_0>2k$ tracks, one of its intervals is unused by the new admissible linkage, contradicting uniqueness. Thus each block has size at most $t(\lambda t+1)\le(k+\lambda+1)^{O(k)}=A$, after increasing the absolute constant in $A$. Multiplying by at most $1+b_0|X|\le A$ blocks and at most $A$ records gives a packing of size at most $A$.

\subhead{Hitting the windows}
Each window uses $b_0$ intervals, and the packing has size at most $A$. The interval theorem therefore gives a hitting set $Y\subseteq V(F)\setminus X$ with $|Y|\le2b_0^2A\le A$, after increasing the absolute constant in $A$. Take $Z$ from Lemma~\ref{lem:sweep}. If a connected set $D$ in $R-Z$ violates the conclusion, construct $H$ from $Q=\pi(D)$ as above. By Lemma~\ref{lem:sweep} the spans of $D$ on its $b_0$ tracks avoid $Y$. With one jump per edge of $H$ they give a window missed by $Y$, a contradiction.
\end{proof}

\subsection{Removing branches one piece at a time}\label{sec:core}\label{sec:thin}
Using the paths of bridges from Lemma~\ref{lem:stem}, we now isolate each branching region behind a single track. A \emph{run} is a maximal interval of $F-Z$ and lies on a single track of $F-X$. We call a run \emph{branching} if it has neighbors on three or more other tracks in $R-Z$.

\begin{lemma}\label{lem:compare}
Some choice of nonbranching runs gives $\bag(R)\le A(1+\bag(J))$, where $J$ consists of $F$ and the jumps of $R$ between the chosen runs.
\end{lemma}
\begin{proof}
Discard each component of $R-Z$ on fewer than $b_0$ tracks as a single piece. In any remaining component we can extend a connected union of runs on at most $b_0$ tracks to one on exactly $b_0$ tracks by adding adjacent runs one at a time.

\subhead{Selecting runs for removal}
Consider connected unions $D$ of runs on at most $b_0$ tracks subject to one condition.
\begin{quote}
For every $v\in V(\pi(D))$, there is a vertex $w\in V(\pi(D))$ such that $\deg_{\pi(D)}(w)\ge3$ and $\operatorname{dist}_{\pi(D)}(v,w)\le4k$.
\end{quote}
We take the inclusion-maximal such unions as pieces. A branching run and three neighboring runs on distinct other tracks satisfy this condition, so the pieces cover every branching run.

\subhead{Size and boundary}
For any such $D$ put $Q=\pi(D)$. We claim that $Q$ has at most $7k$ vertices and at most one vertex at distance exactly $4k$ from the nearest branch vertex.

Extend $D$ to $b_0$ tracks. Its enlarged projection still contains all the branch vertices of $Q$ as branch vertices. By Lemma~\ref{lem:stem} it contains a path $P$ of at least $b_0-2k=98k$ vertices whose edges are bridges and whose internal vertices have degree two. Deleting the edges of $P$ leaves isolated internal vertices and two end components, each containing one endpoint of $P$ and at most $2k$ vertices outside $P$, hence at most $2k+1$ vertices each.

Every branch vertex of $Q$ lies in an end component. The $4k$-neighborhoods of the two components are disjoint and nonadjacent, as $P$ has at least $98k-1>8k+1$ edges, so the connected graph $Q$ lies in just one of them. That end component has at most $2k+1$ vertices, and its $4k$-neighborhood adds at most $4k$ vertices of $P$. This gives $|V(Q)|\le 2k+1+4k\le7k$. Its part in the end component is connected, since the only edge out is a bridge. It contains a branch vertex, so distances there to the nearest branch vertex in $Q$ are at most $2k$. The rest of $Q$ is a prefix of $P$ from this end. Distances increase by one per edge, proving the claim.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.90cm,>=Stealth,line cap=round,font=\small]
\fill[bccBlue!6,rounded corners=3pt] (-.35,-.87) rectangle (3.1,.87);
\draw[ink,thick] (0,.5)--(.73,-.17)--(0,-.53)--(0,.50) (.73,-.17)--(1.56,0)--(2.45,0)--(4.30,0)--(5.30,0)
 (6.72,0)--(9.62,0) (1.56,0)--(2.06,.58);
\draw[bccGray,densely dotted,thick] (5.30,0)--(6.72,0);
\foreach \x/\y in {0/.5,0/-.53,2.06/.58,2.45/0,4.3/0,5.30/0,6.72/0,7.68/0,8.64/0}
\fill[ink](\x,\y)circle(1.95pt);
\foreach \x/\y in {.73/-.17,1.56/0}\fill[bccBlue](\x,\y)circle(3.05pt);
\draw[bccTeal!85!black,semithick,<->] (1.56,-1.1)--node[fill=white] {distance $4k$ from the nearest branch vertex} (9.62,-1.1);
\foreach \y in {-.66,.66}{
\draw[bccRed,dashed,very thick](9.62,0)--(11.21,\y);
\draw[draw=bccRed,fill=white,thick](11.21,\y)circle(2.75pt);}
\fill[bccTeal!85!black](9.62,0)circle(3pt);
\node[align=center,right] at (11.48,0){two new\\tracks?};
\node[above,bccBlue] at (1.35,.89){end component};
\node[above] at (6.03,.17){prefix of $P$};
\end{tikzpicture}
\caption{The blue vertices branch in $Q$. Only the green vertex can have a new neighbor outside the piece. Adding both dashed edges would make it a branch vertex too.}
\label{fig:arms}
\end{figure}

\subhead{One attachment track}
Two such pieces that meet or are adjacent have a connected union on at most $7k+7k=14k\le b_0$ tracks. In this union, old degrees cannot decrease and old distances cannot increase, so the condition persists and the pieces coincide by maximality.

Let a run outside a piece $D$ have a neighbor in $D$. Its track must be new to $Q$, or we could add the run. For the same reason, its neighbor's track must be at distance $4k$ from the nearest branch vertex. There is only one possible such vertex (Figure~\ref{fig:arms}). If two distinct new tracks occurred, we could add one adjacent run on each. Adding both runs uses at most $7k+2\le b_0$ tracks, makes the boundary vertex a branch vertex, and puts the two new vertices within one step of it. This contradicts maximality, so all outside neighbors in $R-Z$ lie on one track $T$.

\subhead{Recovering the width}
We keep the runs outside all pieces; none is branching, so we can form $J$ from them as in the statement. The pieces are pairwise nonadjacent, and each has at most one attachment track; we use sweeps to add them back to a tree decomposition. First, temporarily shorten each path of $F$ to the subsequence of its kept vertices, joining consecutive survivors. This gives a minor of $J$, since all omitted vertices have only links in $J$. In particular the kept vertices of each track still form a path, even if some intervening runs were discarded (Figure~\ref{fig:recover}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.89cm,>=Stealth,font=\small,line cap=round]
\foreach \j/\lab in {0/{track $T$},5.3/{after shortening},10.6/{after the sweep}}{
\begin{scope}[shift={(\j,0)}]
\node at (1.65,-.62){\lab};
\draw[ink,thick](0,0)--(3.30,0);
\foreach \x in {0,2.2,3.3}\fill[ink](\x,0)circle(2.25pt);
\end{scope}}
\draw[bccGray,very thick] (.53,0)--(1.65,0);
\foreach \x in {.53,1.09,1.65}\draw[bccGray,thick,fill=white](\x,0)circle(2.25pt);
\draw[->,bccGray,thick] (3.76,.05)--(4.87,.05) (9.06,.05)--(10.17,.05);
\draw[bccTeal!85!black,very thick](10.6,0)--(11.26,.79)--(12.15,.79)--(12.8,0)--(13.37,.42)--(13.90,0);
\foreach \x/\y in {11.26/.79,12.15/.79,13.37/.42}\fill[bccTeal!85!black](\x,\y)circle(2.35pt);
\foreach \x in {10.6,12.8,13.9}\fill[ink](\x,0)circle(2.25pt);
\end{tikzpicture}
\caption{Shorten $T$ to its kept vertices before putting back $D$ (green). The white vertices can belong to other pieces. Each of those pieces gets its own sweep.}
\label{fig:recover}
\end{figure}

For each piece $D$ with attachment track $T$, sweep its tracks together with $T$ by Lemma~\ref{lem:sweep}. There are at most $7k+1\le b_0$ of them. Reverse the sweep if necessary to agree with the order on $T$. Add a path in sweep order restricted to $D$ and the kept vertices of $T$. For a discarded whole component use its tracks alone and restrict to the component. Each discarded vertex returns on exactly one sweep path. Different sweep paths can share only kept vertices.

Cut each sweep path at its kept vertices. Each added section is parallel to an edge, hangs from one vertex or is a separate path. The bag size stays at most $\max\{3,\bag(J)\}$. For example, suppose the added path parallel to $ab$ is $b=x_0,x_1,\ldots,x_t=a$. Start at a bag containing $a,b$ and attach a chain with bags $\{a,x_{i-1},x_i\}$ for $1\le i\le t$. Each new bag has size at most three.

\subhead{Restoring the edges}
Fix this decomposition before adding vertices to bags. Edges of $R-Z$ between kept vertices are already present. For each piece $D$, every edge $xy$ of $R-Z$ meeting $D$ has both ends on its sweep path. Indeed, a whole component has no outside neighbors, and any other piece has only kept vertices of $T$ as outside neighbors.
For $x$ earlier than $y$, add $x$ to all bags of the fixed decomposition meeting the subpath $[x,y]$, as in Section~\ref{sec:lists}. These bags form a subtree containing the original subtrees of both $x$ and $y$. Thus the edge is covered and the bags of $x$ stay connected.

Charge each new $x$ in a bag to a vertex $v$ originally in that bag on $[x,y]$. Then $x$ precedes $v$, so $xy$ crosses the cut just before $v$ in the full sweep. Each $v$ receives at most $c_0$ charges per piece. There are at most $k+|Z|$ pieces, because they are disjoint and each contains one of the at most $k+|Z|$ runs of $F-Z$. Thus each original bag vertex is charged at most $c_0(k+|Z|)$ times. Adding $Z$ to every bag now covers all edges of $R$ with bag size at most
\[
 \max\{3,\bag(J)\}\bigl(1+c_0(k+|Z|)\bigr)+|Z|.
\]
Since $|Z|\le A$ and $c_0=b_0+b_0^2B$, this is at most $A(1+\bag(J))$.
\end{proof}

\section{Finding the ordered grid}\label{sec:gridproof}
We draw $J$ with almost all faces rectangular. We obtain the rows by crossing the rectangles in one direction, and the jumps for each column by following them in the other direction.

\subsection{Rectangular faces}\label{sec:faces}
Draw each path of $F$ in a narrow rectangle. By Lemma~\ref{lem:compare} each kept run has at most two neighboring tracks. Assign them to different sides of the run. Group the jumps by their pair of runs. Each group occupies a consecutive range of ends on each assigned side, since the ends there all go to one track in monotone matching order (Figure~\ref{fig:rails}). Attach a strip for each group, twisting it if necessary.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.91cm,y=.82cm,font=\small,line cap=round]
\draw[bccGray,densely dashed,thick] (5.8,0)--(7.1,0);
\foreach \x/\xx/\y/\col/\nm in {0/5.8/0/bccBlue/a_1,7.1/12.9/0/bccBlue/a_2,.45/9.2/1.28/bccTeal/b,1.7/5/-1.28/bccTeal/c,8/12.5/-1.28/bccTeal/d}{
  \draw[\col!88!black,line width=1.9pt] (\x,\y)--(\xx,\y);
  \node[right,fill=white,inner sep=1.7pt] at (\xx+.05,\y) {$\nm$};
}
\foreach \x/\xx/\y in {.9/1.1/1.28,2.8/2.35/1.28,4.9/4.5/1.28,7.85/7.2/1.28,9.9/8.7/1.28,2.1/1.95/-1.28,3.3/3.0/-1.28,4.9/4.65/-1.28,8.4/8.25/-1.28,10.2/10.3/-1.28,11.65/12.15/-1.28}{
   \draw[ink,thick] (\x,0)--(\xx,\y);
   \fill[ink] (\x,0) circle(1.6pt);
   \fill[ink] (\xx,\y) circle(1.6pt);
}
\node[bccGray!80!black,below,font=\footnotesize] at (6.52,-.17) {gap};
\end{tikzpicture}
\caption{Two runs $a_1,a_2$ of one track. The jumps to $b$ occupy successive ranges on its lower side. The jumps to $c,d$ use the opposite side of $a_1,a_2$.}
\label{fig:rails}
\end{figure}

Draw one jump per strip and cap the boundary circles of a regular neighborhood. In a component with $p$ paths and $s$ strips, the path neighborhoods contribute $p$ to the Euler characteristic, and each strip decreases it by one. Thus the regular neighborhood has Euler characteristic $p-s$. Capping its $f$ boundary circles gives $2-g=p-s+f$, and $g+f=s-p+2\le(k+|Z|)^2+2\le A$ (since deleting $|Z|$ vertices from the at most $k$ paths of $F$ leaves at most $k+|Z|$ runs, and therefore $s\le\binom{k+|Z|}{2}$).

Add the remaining jumps in parallel. Each new face is a \emph{rectangle} bounded by two successive jumps and two path sections. Mark all vertices incident with the $f$ remaining faces, called \emph{original faces}. This marks every path end, since the ends of the narrow rectangles are free of strips.

The original faces cover all marks, and their number is bounded by $A$; this lets us find nested disks avoiding the marks when the treewidth is large enough.

\subsection{Nested disks}\label{sec:ball}
For the $m=h(h-1)$ required jumps, we seek $t=h(\lambda m+1)$ candidate columns. Put $q=h+t+1$. By \citet[Lemma~9]{misc:dvorak:ARXIV:16}, a component with
\[
  \tw>12(g+1)\lceil\sqrt{g+f+1}\rceil(q+2)
\]
contains nested closed disks $\Delta_0\supset\cdots\supset\Delta_q$ bounded by pairwise vertex-disjoint cycles $C_0,\ldots,C_q$. The interior of $\Delta_0$ contains no mark and the interior of $\Delta_q$ contains a vertex. Here the $f$ original faces cover the marks, regardless of their lengths.

Such a component exists for sufficiently large absolute $a,b$ in Lemma~\ref{lem:grid}. Otherwise $t=h\bigl(\lambda h(h-1)+1\bigr)$ gives $q=h+t+1=\lambda h^2(h-1)+2h+1=O((\lambda+1)h^3)$. Since $g,f\le A$, the threshold above is at most $12(A+1)\lceil\sqrt{2A+1}\rceil(q+2)=A\cdot O((\lambda+1)h^3)$, after increasing the absolute constant in $A$. Allowing one more for the bag size gives the same bound for every component of $J$. The same bound holds for $\bag(J)$, so \eqref{eq:sparse} and Lemma~\ref{lem:compare} give $\bag(G)\le A(1+\bag(J))\le(k+\lambda+1)^{O(k)}h^{O(1)}$, contrary to the hypothesis. Increase $a$ if needed to cover the Euler genus bound as well.

For $i\ge1$, every face incident with a vertex of $\Delta_i$ is a rectangle contained in $\Delta_{i-1}$. Indeed, the vertex is unmarked and strictly inside $C_{i-1}$, and the open face cannot cross this cycle.

\subsection{Rows across rectangles}\label{sec:passes}
\noindent\emph{\textbf{Proof of Lemma~\ref{lem:grid}\textup{(ii)}.}}\quad
The surface and its Euler genus bound come from Sections~\ref{sec:faces} and~\ref{sec:ball}; using the mark-free nested disks from Section~\ref{sec:ball}, we now cross $h$ links to construct the rows and the disk in \textup{(ii)}.

Cross a link incident with a vertex inside $\Delta_q$. Continue across the rectangle to a link on the opposite path section. Cross it and repeat, always at interior points. Stop just after crossing the $h$th link. Each step from a link with an end in $\Delta_i$ stays in $\Delta_{i-1}$, so all $h-1$ rectangles lie in $\Delta_{q-(h-1)}=\Delta_{t+2}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.00cm,y=.85cm,font=\small,>=Stealth,line cap=round,line join=round]
\fill[bccTeal!7] (0,-.64)--(9.8,-.64)--(9.8,1.28)--(8.5,1.28)--(8.5,2.56)--(10.6,2.56)--(10.6,4.48)--(0,4.48)--cycle;
\fill[bccBlue!9] (0,-.64)--(4.95,-.64)--(4.95,1.28)--(6.1,1.28)--(6.1,2.56)--(3.9,2.56)--(3.9,4.48)--(0,4.48)--cycle;
\filldraw[bccTeal!90!black,fill=bccTeal!18,rounded corners=3pt] (.91,-.5) rectangle (1.49,4.34);
\foreach \x/\y in {.35/0,1.9/0,3/0,6.8/0,8.7/0,11.7/0,.55/1.28,2.2/1.28,3.1/1.28,4.8/1.28,7.1/1.28,9.3/1.28,11.3/1.28,.22/2.56,2.55/2.56,5.65/2.56,7.65/2.56,9.6/2.56,12.0/2.56}
   \draw[bccGray!88] (\x,\y)--(\x,\y+1.28);
\foreach \y/\i in {3.84/1,2.56/2,1.28/3,0/4}{
 \draw[ink,thick,->] (-.13,\y)--(12.67,\y);
 \node[left] at (-.16,\y) {$P_{\i}$};
}
\draw[bccBlue,line width=1.75pt] (3.9,4.48)--(3.9,2.56)--(6.1,2.56)--(6.1,1.28)--(4.95,1.28)--(4.95,-.64);
\draw[bccTeal!85!black,line width=1.75pt] (10.6,4.48)--(10.6,2.56)--(8.5,2.56)--(8.5,1.28)--(9.8,1.28)--(9.8,-.64);
\draw[bccRed,very thick,->] (1.2,4.25)--(1.2,-.4);
\draw[bccRed,dashed,very thick,->] (1.35,1.92)--(11.85,1.92);
\node[bccRed,above] at (1.2,4.36) {$\alpha$};
\node[bccBlue,above] at (3.90,4.48) {$C_j$};
\node[bccTeal!85!black,above] at (10.6,4.48) {$C_{j-1}$};
\foreach \x/\y in {3.9/3.84,3.9/2.56,4.95/1.28,4.95/0,10.6/3.84,8.5/2.56,8.5/1.28,9.8/0}
    \draw[ink,thick,fill=white] (\x,\y) circle (2.65pt);
\foreach \x/\y in {6.1/2.56,6.1/1.28,10.6/2.56,9.8/1.28}
    \fill[ink] (\x,\y) circle(1.8pt);
\draw[<->,ink] (5.04,-.51)--node[fill=bccTeal!7,inner sep=1pt,font=\footnotesize]{one interval} (9.71,-.51);
\end{tikzpicture}
\caption{The thin disk around $\alpha$ orders the rows. The dashed walk between $P_2$ and $P_3$ crosses $C_j$ at the blue jump, after both first visits to $C_j$ (white dots) and before either visit to $C_{j-1}$.}
\label{fig:passes}
\end{figure}

\paragraph{Disjoint rows from crossings.}
Take a disk strictly inside $\Delta_0$ containing $\Delta_1$ in its interior, with boundary transverse to $F$ and avoiding vertices. There are no path ends inside, so $F$ cuts the disk into regions by disjoint arcs with ends on the boundary. The regions form a tree with one edge per arc, since each arc splits a region in two.

Consecutive crossings are on different paths of $F$, so the corresponding walk in the tree never immediately retraces an edge. A walk in a tree with this property visits each region at most once and crosses each tree edge at most once. Thus we obtain a simple arc $\alpha$ crossing $h$ distinct arcs of $F$. A thin disk around $\alpha$ meets $F$ only in short sections of the crossed links.

Direct the arcs from left to right in the thin disk, in order along $\alpha$. Start row $P_i$ at the tail of the $i$th crossed link and follow its path of $F$ in the chosen direction, stopping just before the first vertex on $C_1$. Such a vertex exists since the arc ends outside $\Delta_1$. Draw the paths of $F$ in other components in a spare disk. This establishes Lemma~\ref{lem:grid}\textup{(ii)}.

\subsection{Columns along strips}\label{sec:columns}
\noindent\emph{\textbf{Proof of Lemma~\ref{lem:grid}\textup{(i)}.}}\quad
Having ordered the rows for \textup{(ii)}, we now select the column jumps for \textup{(i)}. Record on each row its first visit to $C_j$ for $j=t+1,t,\ldots,2$. Nesting gives this order. Start an interval at each such vertex, including the initial prefix in the first interval. The indices $t+1,t,\ldots,2$ give exactly $t$ intervals on each row.

\paragraph{A jump for each cycle.}
Between $P_i$ and $P_{i+1}$ start in the rectangle crossed by $\alpha$. Walk to the right through its strip, crossing successive jumps at interior points until reaching the original face beyond the last jump (Figure~\ref{fig:passes}). Up to the ends of the rows, we advance along both of them, since the strip preserves their relative directions at $\alpha$.

Fix $j\in\{t+1,\ldots,2\}$. The walk starts in $\Delta_{t+2}$, strictly inside $C_j$, and ends outside $C_j$ since the original face has marked vertices. These marks lie outside the interior of $\Delta_0$, which contains $\Delta_j$. Indeed, an open face cannot cross $C_j$. The walk stays in the interiors of rectangles and jumps, so it can meet $C_j$ only at a jump. Take the first such jump.

All rectangles traversed so far lie in $\Delta_j$, since their interiors cannot cross $C_j$. The closures of these rectangles contain both row sections from the links crossed by $\alpha$ up to the chosen jump. Since these closures lie in $\Delta_j\subseteq\operatorname{int}\Delta_{j-1}$, neither section has reached $C_{j-1}$. Both jump ends are on $C_j$, at or after the first visits to $C_j$ and before the first visits to $C_{j-1}$. Thus each end lies in the interval indexed by $C_j$.

\paragraph{Choosing the jumps.}
Since $t=h(\lambda m+1)$, group the $t$ intervals on each row into $h$ consecutive blocks of $\lambda m+1$. For each of the $h-1$ pairs of neighboring rows and each of the $h$ blocks ($m=h(h-1)$ groups in total), we have $\lambda m+1$ choices. For example, if $h=3$, the two pairs of neighboring rows and the three blocks give $m=6$ groups. These $m$ groups are disjoint since the rows are disjoint and the cycles share no vertices. The selection argument of Appendix~\ref{sec:orders} gives simultaneous conflict-free choices. On each row $P_i$, merge the consecutive intervals in block $j$ into one interval $I_{i,j}$. The selected jump for the $j$th block and the neighboring rows $P_i,P_{i+1}$ then joins $I_{i,j}$ to $I_{i+1,j}$, as required by Lemma~\ref{lem:grid}\textup{(i)}.\hfill$\square$\par

\end{document}